\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.08in,heightrounded]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{microtype,booktabs,tabularx,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,citecolor=MidnightBlue,linkcolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Classical Sampling and Fault-Tolerant Computation in Warm Quantum Devices},
  pdfauthor={Harjas Sandhu},pdfsubject={Continuous local thermal noise, joint sampling, and fault tolerance}}
\allowdisplaybreaks[2]
\setlist{topsep=4pt,itemsep=2pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\TV}{\operatorname{TV}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\BPP}{\mathsf{BPP}}
\newcommand{\BQP}{\mathsf{BQP}}
\newcommand{\dd}{\mathrm{d}}

\newcommand{\id}{\mathrm{id}}
\newcommand{\cR}{\mathcal R}
\newcommand{\bE}{\mathbb E}
\newcommand{\cL}{\mathcal L}

\newcommand{\ad}{\operatorname{Ad}}
\newcommand{\prob}{\mathbb P}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\floor}[1]{\left\lfloor#1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}
\newcommand{\dk}{d_\diamond}

\begin{document}
\begin{center}
{\LARGE\bfseries Classical Sampling and Fault-Tolerant\\[2pt] Computation in Warm Quantum Devices\par}
\vspace{1.05em}
{\large Harjas Sandhu\par}
\vspace{0.35em}
The University of Queensland\\
\href{mailto:harjas.sandhu@student.uq.edu.au}{harjas.sandhu@student.uq.edu.au}
\end{center}
\vspace{0.55em}
\begin{center}
\textbf{Abstract}
\end{center}
\vspace{-0.25em}
\noindent
Consider a two-dimensional qubit array under bounded-range Hamiltonian control and independent continuous thermal noise. Let \(J\) bound the interaction strength incident on a site, \(\gamma\) be the longitudinal relaxation rate, \(b\) the stationary polarization, and \(\Gamma_2\ge\gamma/2\) the transverse decay rate. We give a common low-polarization window in which every prescribed drive from the bath product has a polynomial-bit classical sampler for the entire local terminal record, and every common continuation loses the distinction between two earlier physically accessible writes. The sampler applies at every time, including binary-encoded times, with arbitrary local terminal POVMs and at the pure thermal-relaxation endpoint. Its proof bounds conditional dependence in an outcome average and evaluates the resulting local queries by a spatial separator. For arbitrary product initial states a separate theorem has sufficient polarization of order \((\gamma/J)/\log^{3/2}(2J/\gamma)\) and a logarithmic exposure onset at small \(\gamma/J\). At a larger sufficient constant times \((\gamma+\Gamma_2)/J\), protected computation can continue for arbitrary logical durations with the bath as the sole source of renewed purity. A reversible refrigerator and a moving bank layout implement the required refresh during simultaneous noise. Constant-error sampling of those devices would imply \(\BQP=\BPP\). The two bounds give the same polarization scale for fixed \(\Gamma_2/\gamma\), with an intervening regime left open.

\section{Introduction}
\label{sec:intro}

Noise can destroy a quantum state written into a device while a recent drive still leaves correlations in its image. A terminal measurement can therefore answer a question about that drive even after the original state has become inaccessible. The computational question is whether a classical algorithm can reproduce all the measured bits with their joint distribution. The engineering question is whether the same bath that destroys the earlier write can also supply the purity needed to keep a protected computation running.

An unpolarized local bath removes purity. A polarized one restores a weak bias to idle spins, which a controller can concentrate into usable ancillas. In two spatial dimensions a square of side proportional to \(1/|b|\) contains enough bath spins for a fixed-fidelity physical blank. Its geometric transport time is of order \(1/(J|b|)\). The comparison with the relaxation time \(1/\gamma\) explains the scale \(|b|\asymp\gamma/J\). This argument alone neither rules out storage in a distributed encoding nor samples a correlated terminal image. We prove both statements in a shared sufficient window.

Trivedi and Cirac established qualitative weak-noise hardness for continuous Hamiltonian dynamics with a class of biased resets \cite{TrivediCirac}. Quantum refrigeration from noise goes back to Ben-Or, Gottesman and Hassidim \cite{BOGH}, and Shtanko and Sharma give quantitative bounds for digital circuits with interlayer noise \cite{ShtankoSharma}. Here one bath acts through every gate, idle and transport pulse in both regimes.

\section{Model and results}
\label{sec:model}

Take \(n\) qubits at a finite, explicitly listed subset \(\Lambda\subset\mathbb Z^2\). Distances are in the maximum norm. With \(\hbar=1\), a prescribed Hamiltonian \(H(t)=\sum_X H_X(t)\) satisfies
\begin{equation}
 \operatorname{diam}(X)\le R,\qquad
 \sum_{X\ni i}\norm{H_X(t)}\le J
 \quad(i\in\Lambda).
 \label{eq:incidence}
\end{equation}
Here \(R\ge1\) is fixed and \(J>0\). Terms may overlap, act simultaneously and fail to commute. Controls can also turn terms off. Their schedule is fixed before the run. Write \(\sigma_-=|0\rangle\langle1|\), \(\sigma_+=\sigma_-^\dagger\), and \(\mathcal D[L](A)=LAL^\dagger-\{L^\dagger L,A\}/2\). The state obeys
\begin{align}
 \dot\rho&=-i[H(t),\rho]+\sum_i \cL_b^{(i)}(\rho), \label{eq:model}\\
 \cL_b&=\frac{\gamma(1+b)}2\mathcal D[\sigma_-]
        +\frac{\gamma(1-b)}2\mathcal D[\sigma_+]
        +\frac{\Gamma_2-\gamma/2}{2}\mathcal D[Z]. \nonumber
\end{align}
We take \(\gamma>0\), \(|b|<1\) and \(\alpha=\Gamma_2/\gamma\in[1/2,\infty)\) finite. The stationary spin state is \(\tau_b=(I+bZ)/2\). An idle sends \(z\) toward \(b\) at rate \(\gamma\) and damps \(x,y\) at rate \(\Gamma_2\). For a site of bare gap \(\Delta>0\) obeying thermal detailed balance at inverse temperature \(\beta\), \(b=\tanh(\beta\Delta/2)\). The local jumps stay fixed when \(H(t)\) changes. At \(\alpha=1\) the generator is exact replacement, \(\cL_b=\gamma(\cR_{\tau_b}-\id)\) with \(\cR_\sigma(A)=\sigma\Tr A\). At \(\alpha=1/2\) only excitation and relaxation act. A common \(X\) conjugation handles \(b<0\).

All spins, including work spins, are present and exposed from the start. A bath start is \(\tau_b^{\otimes n}\). When a different initial state is allowed, we specify it. The only measurements are listed local POVMs \((E_{i,a})_a\) at time \(T\), with full record law
\begin{equation}
 P(a_1,\ldots,a_n)=\Tr\!\left[\rho(T)\bigotimes_{i=1}^n E_{i,a_i}\right].
 \label{eq:readout}
\end{equation}
Classical postprocessing after the run may use all outcomes. No external fresh spins, mid-circuit measurements, feedback, bath records or postselection enter the model. Hamiltonian control supplies work. The Lindblad model specifies rates and stationary polarization. Refrigeration power requires an additional physical model.

\paragraph{Numerical access.}
The bit model lists rational bounded-support matrices on constant or densely listed matrix-polynomial time panels, rational endpoints, and rational product states and effects. Panel polynomials can be listed in a coordinate rescaled to \([0,1]\) on each panel. \(T\) and positions are binary encoded. Let \(B\) be the complete binary input length, including every listed outcome and the control schedule. One may supply fixed rational bath parameters, or fixed parameters with polynomial-cost precision access and certified slack in the tested sufficient inequalities. A bath-start flag specifies the exact stationary product. The analytic estimates hold for bounded, measurable controls. The work claims use the listed representation. We use \(\TV(P,Q)=\frac12\sum_a|P(a)-Q(a)|\), trace distance \(\frac12\|\rho-\sigma\|_1\), and \(\dk(\Phi,\Psi)=\frac12\|\Phi-\Psi\|_\diamond\).

\paragraph{A shared sufficient window.}
Put \(r=\gamma/J\), \(u=\max(1,2/r)\), \(S_0=2564\), \(t_\circ=2^{-28}\), and \(p_\circ=(t_\circ/256)^{32}/4\). Choose \(w\) as the least power of two at least \(A_R u\), where the explicit range-only constant \(A_R\) is defined in \eqref{eq:width-search}. Define
\begin{equation}
 b_{\rm hot}=\frac{p_\circ}{2w\sqrt{2S_0}} .
 \label{eq:hot}
\end{equation}
This is a computable positive sufficient radius and is at least \(p_\circ/(4A_R u\sqrt{2S_0})\). The same value \eqref{eq:hot} will be used for both sampling and write loss, for every finite \(\alpha\ge1/2\). Constants in the bit work can depend on the fixed rates and range.

\begin{theorem}[Sampling the entire terminal readout]\label{thm:sampling}
Assume \(|b|\le b_{\rm hot}\). For every listed drive, bath-product launch, product of local terminal POVMs, and \(T\ge0\), there is a classical randomized algorithm whose output is within \(\epsilon\) of \eqref{eq:readout} in total variation. Its bit work is polynomial in \(B\) and \(1/\epsilon\), for fixed class parameters. There is no positive exposure onset. If \(\alpha=1\), the proof also works with \(u=\max(1,1/r)\), slabs in \(\gamma t\) units and \(p_\circ/(w\sqrt{2S_0})\) in place of \eqref{eq:hot}.
\end{theorem}

\begin{theorem}[Loss of a physically accessible write]\label{thm:memory}
Under the same condition \(|b|\le b_{\rm hot}\), two earlier drives from the bath product followed by the same prescribed continuation of physical duration \(t\) give final states of trace distance at most
\begin{equation}
 \min\{1,Cn\, e^{-c\gamma t}\}.
 \label{eq:memory-head}
\end{equation}
The constants are independent of the histories, the common continuation, and \(n\). The write may be distributed by the earlier drives. For an arbitrary joint input on any \(q\) initially occupied sites and an inaccessible reference, with the other sites initially in the independent bath product, the final state is within \(\min\{1,C4^q n e^{-c\gamma t}\}\) of a state on the array tensor the original reference marginal. The array state in this comparison depends only on a terminal part of the common continuation (and the class, clock and geometry). The location of the \(q\) sites is unrestricted. All bounds hold before arbitrary joint decoding.
\end{theorem}

\begin{theorem}[Bath-powered fault-tolerant computation]\label{thm:ft}
There exist computable constants \(b_0>0\) and \(c_{\rm FT}>0\), specified by the compressor and fixed geometric code in \eqref{eq:choose-hard}, such that the bath-start model implements fault-tolerant universal quantum circuits whenever \(0<|b|\le b_0\) and
\begin{equation}
  (1+\alpha)r\le c_{\rm FT}|b|.
  \label{eq:hard}
\end{equation}
For a compiled geometric fault-tolerant circuit with \(N_{\rm FT}\) wires and \(D_{\rm FT}\) ticks, the occupied area and running time are
\begin{equation}
 O\!\left(N_{\rm FT}(1+\alpha)|b|^{-2}\log(2/|b|)\right),
 \qquad O\!\left(\frac{D_{\rm FT}}{(1+\alpha)\gamma}\right).
 \label{eq:running}
\end{equation}
The circuit uses predetermined one-site and nearest-neighbour controls and a terminal product measurement with classical decoding. It reproduces the specified logical output distribution to any requested accuracy with resource growth polynomial in the routed circuit size and polylogarithmic in the inverse logical error. For fixed positive parameters in \eqref{eq:hard}, a polynomial-bit \(1/10\)-TV sampler for the complete physical readout would imply \(\BQP=\BPP\). This hardness applies beyond any fixed onset in \(\gamma T\).
\end{theorem}

\begin{figure}[htbp]
 \centering
 \begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \fill[RoyalBlue!13] (0,0) rectangle (4.15,1.3);
 \fill[gray!13] (4.15,0) rectangle (7.65,1.3);
 \fill[ForestGreen!15] (7.65,0) rectangle (12.45,1.3);
 \draw[gray!80] (0,0) rectangle (12.45,1.3);
 \draw[gray!80] (4.15,0)--(4.15,1.3) (7.65,0)--(7.65,1.3);
 \node[align=center] at (2.075,.67) {Bath-start sampling\\and write loss};
 \node[align=center] at (5.90,.67) {Open between the\\sufficient bounds};
 \node[align=center] at (10.05,.67) {Fault-tolerant computation\\and sampling hardness};
 \draw[-{Latex[length=2mm]}] (0,-.23)--(12.83,-.23);
 \foreach \x/\lab in {0/{0},4.15/{b_{\rm hot}},7.65/{(1+\alpha)r/c_{\rm FT}},12.45/{b_0}}
   {\draw (\x,-.17)--(\x,-.29); \node[below] at (\x,-.29) {\(\lab\)};}
 \node at (12.87,.025) {\(|b|\)};
 \end{tikzpicture}
 \caption{Sufficient regimes at fixed \(\alpha\) as \(r\) becomes small. Locations are schematic. The left-hand sampling claim starts in the bath product. Write loss tests a common continuation after an earlier physical encoding. The right-hand claim uses active predetermined Hamiltonian controls and the same continuous local noise.}
 \label{fig:regimes}
\end{figure}

\begin{theorem}[Other specified launches]\label{thm:product}
Define \(Q=\ceil{\log_2(2u)}\). For arbitrary product launches, a computable \(c'_R>0\) and an exposure \(s_1=O_R(Q)\) suffice for the conclusion of Theorem~\ref{thm:sampling} whenever
\begin{equation}
 |b|\le c'_R/(u Q^{3/2}),\qquad \gamma T\ge s_1 .
 \label{eq:arbitrary-main}
\end{equation}
The onset is independent of the array size, target error and drive. At the full radius \eqref{eq:hot} a separate bound allows arbitrary initial states after \(O_R(nb^2+\log(2+n/\epsilon))\) exposure, with a size- and error-dependent onset. The sampler in that case only uses a terminal portion of the listed drive.
\end{theorem}

\paragraph{Why the proofs fit together.}
Divide spacetime into square tiles over constant-exposure intervals. An alternating sum over masks measures the change produced by enabling a cluster of tiles. A high Pauli weight is damped by the bath. A low-weight Pauli word cannot touch many separated buffer regions, where it takes real propagation to detect a mask change. This gives a small norm per occupied tile, even with nonzero spatial propagation tails. Deleting a past layer then controls the influence of an earlier write. For sampling, two copies of the signed expansion cancel unless their union links the next outcome to a distant part of the prefix. This permits conditioning on a local window in a mean error over the true outcomes. A second operation, spatial bisection of that window, computes the needed likelihoods at polynomial cost. On the computational side a larger bias allows the controller to retain small summaries of the polarization of many spins, deliver cooled outputs along short routes, and wait for disused banks to refresh while other banks are active.

\section{Sampling a correlated image}
\label{sec:sampler}

A low error on each marginal would give little control over the whole image. For example, the uniform even-parity law has uniform proper marginals, yet the last bit is determined by the others. We instead bound the change in a conditional distribution after discarding distant observations. The bound is averaged over the observations that the experiment actually produces. This permits using sharp local detectors and avoids inverting a rare prefix probability.

\subsection{Physical masks and the open expansion}

Partition the lattice into side-\(w\) squares. Empty squares may be omitted. A cell is one tile in one time slab. Cells are adjacent within a slab at maximum tile distance one, and vertically at identical tile position in consecutive slabs. The maximum degree is ten. For a horizon of at least \(S_0\) in units \(\gamma/2\), partition it into slabs of lengths in \([S_0,2S_0]\). For a shorter run use a single slab. For a set \(U\) of allowed cells, keep only Hamiltonian terms with their whole footprint enabled in each slab. On disabled wires, trace and insert the tracial state. Keep the physical noise on the enabled region. This auxiliary masked evolution is a channel. It implements the real experiment when all cells are allowed.

For a region of \(N\) qubits use relative densities \(v=2^N\rho\) and normalized Schatten norms \(\|A\|_p=(2^{-N}\Tr|A|^p)^{1/p}\). The normalized \(1\)-norm of a relative density difference equals the usual trace norm of the physical difference. The tracial relative density \(I\) is a unit vector for \(p=2\). In one slab on tile set \(C\), let \(\Phi_D\) be its masked map with the subset \(D\subset C\) enabled and other tile factors projected to \(I\). Define the alternating insertion
\begin{equation}
 K_C=\sum_{D\subset C}(-1)^{|C|-|D|}\Phi_D .
 \label{eq:K}
\end{equation}
For nonempty \(C\), \(K_C\) has zero output trace as a map. If \(C\) has spatially separated components, \(K_C\) is the tensor product of their insertions. Both facts follow from trace preservation and independent evolution in the masks, respectively.

An occupied connected set \(G\) of spacetime cells will be called a component. Components are compatible when they are disjoint and have no edge between them. On the terminal sites visited by \(G\) let \(a_G\) denote its relative output operator. To form it, take each slab intersection of \(G\), apply its insertion, contract successive slabs on the spatial wires they share, start other incoming legs at \(I\) or the appropriate original product input, and trace internal outgoing legs. If \(G\) has no terminal cell, its last insertion has zero trace, so the contribution vanishes.

\begin{lemma}[Exact gluing]\label{lem:glue}
For a product launch, the output relative density on an allowed mask \(U\) is the sum over compatible families of nonempty connected components \(G\subset U\) of the tensors \(\bigotimes_G a_G\), completed by \(I\) on uncovered terminal sites. With the condition in Theorem~\ref{thm:sampling}, and for a bath-product launch at any time,
\begin{equation}
 \|a_G\|_1\le t^{|G|},\qquad t=2t_\circ=2^{-27}.
 \label{eq:activity-bound}
\end{equation}
The same statement holds on every induced mask. If a component is fixed, summing the configurations compatible with it gives the physical masked output with its closed neighbourhood removed.
\end{lemma}

\begin{proof}
Single-slab inversion gives \(\Phi_D=\sum_{C\subset D}K_C\), with \(K_\varnothing\) the vacuum projection on all wires and each \(K_C\) extended by those projections outside \(C\). Expand the composition over slabs. Horizontal factorization follows from the support assumption \(R<w\). A vertical output connects to an incoming wire only on a shared tile. On every other wire a projection supplies its trace and a separate identity vector. The product source and these projections factor the terms over the graph components, giving the claimed sum. Fixing \(G\) leaves exactly the admissible configurations in \(U\setminus N[G]\), so inversion in the complement gives a positive normalized masked state. This identity also applies to marginals and to masks with holes.

Appendix~\ref{app:slabs} proves the simultaneous slab estimates. Each internal insertion has \(2\)-to-\(2\) norm bounded by \((t_\circ/2)^{|C|}\). On a bath product the source Hilbert norm of each tile in a full slab is at most two. The first slab is full unless the experiment consists of just one short slab, for which the inserted source norm is bounded by \(t_\circ^{|C|}\). Compose these Hilbert bounds, using the normalized trace and identity vector as unit-norm contractions. Finally \(\|a_G\|_1\le\|a_G\|_2\). This proves \eqref{eq:activity-bound} with the displayed slack. Appendix~\ref{app:source} gives the corresponding open bound for the launches in Theorem~\ref{thm:product}.
\end{proof}

Under the product POVM, use as reference the tracial detector law
\(q=\bigotimes_i q_i\), \(q_i(a)=\Tr(E_{i,a})/2\). Discard zero effects. A measured component induces a real signed density \(g_G\) on its tested terminal coordinates, with \(\|g_G\|_{L^1(q)}\le t^{|G|}\) by trace-norm contraction. Partial observation integrates out coordinates. Write \(f_U\) for a masked likelihood relative to \(q\). The masked total law and its marginals have mass one. The component factors can have either sign.

\subsection{Averaged conditional screening}

\begin{lemma}[Distant observation bound]\label{lem:screen}
Let \(A\) denote observations in one terminal tile \(v\), and \(B',C\) disjoint sets of other observations. Suppose every tile measured in \(C\) is at graph distance at least \(\ell\) from \(v\). Under \eqref{eq:activity-bound},
\begin{equation}
 \bE_{P_{B'C}}\TV\big(P(A\mid B',C),P(A\mid B')\big)
 \le \sqrt{2}\,\frac{(300\sqrt t)^{\ell+1}}{1-300\sqrt t}.
 \label{eq:screen}
\end{equation}
There is no bound required on the number of outcomes in \(B',C\) or their probabilities.
\end{lemma}

\begin{proof}
Use densities \(f\) of the respective marginals with respect to \(q\) and put
\[
 D(a,z,c)=f_{AB'C}(a,z,c)f_{B'}(z)-f_{AB'}(a,z)f_{B'C}(z,c),
 \qquad d(z)=\int |D(a,z,c)|\,\dd q_A\dd q_C .
\]
The required distance is \(\tfrac12\int d(z)/f_{B'}(z)\,\dd q_{B'}\). At zero prefix mass set this integrand to zero. Positivity of the four marginal densities and their common \(B'\)-marginal give \(d(z)\le2f_{B'}(z)^2\), so the distance is at most \(\int\sqrt{d(z)/2}\,\dd q_{B'}\).

Expand each product using two replicas with the \(B'\) outcomes identified. In the union of the occupied cells of the two replicas, fix the component \(S\) touching \(v\) and mark each vertex of \(S\) by the replica memberships (first, second, or both). This determines the interior components in both replicas. Outside \(S\) the two complementary sums are the physical masked densities on the same allowed set \(U\setminus N[S]\). If \(S\) misses the tiles measured in \(C\), the two terms cancel after exchanging the exterior replicas. Within \(S\) the measurement assignment agrees in both terms because \(C\) is absent there. Exchanging the exterior merely changes which one of its two identical laws supplies \(C\). If \(v\) is absent in both replicas, \(A\) is tracial and independent in each fixed contribution on \(U\setminus\{v\}\), and the same cancellation applies. Thus only \(S\) with \(|S|\ge\ell+1\) remain.

For one surviving labelled \(S\) and one sign of \(D\), take absolute values after the two exterior sums. The exclusive outcome variables \(a,c\) belong to only one replica each, and the interior and exterior variables are disjoint within each. Integrating them first in the absolute product gives the two corresponding marginal masses as functions of \(z\). The integral in \(z\) of the square root of their product is at most the geometric mean of the two full masses, by Cauchy--Schwarz. Each exterior mass is one. The two interior masses are bounded by \(t^{|S_1|}\) and \(t^{|S_2|}\), where \(S_i\) consists of the vertices present in replica \(i\). Their geometric mean is at most \(t^{|S|/2}\). The inequality \(\sqrt{\sum x}\le\sum\sqrt x\) for nonnegative \(x\) allows this estimate separately for every \(S\) and sign. There are at most \(100^m\) connected \(m\)-sets containing a given root, by encoding a deterministically ordered rooted spanning tree by its depth-first walk of length \(2m-2\). Multiply by at most \(3^m\) replica labels, the two signs, and \(1/\sqrt2\). The resulting geometric series is \eqref{eq:screen}.
\end{proof}

\subsection{Reduction to a spatial box}

In addition to the conditional estimate, the same expansion supports deletion.

\begin{lemma}[Deleting an unobserved part of spacetime]\label{lem:deletion}
Deleting one allowed cell whose ambient distance from the tested terminal cells is at least \(L-1\), \(L\ge1\), changes their joint law by \(L^1\) distance at most
\begin{equation}
 \frac{(100t)^L}{1-100t}.
 \label{eq:del}
\end{equation}
The bound also holds in normalized trace norm for the open terminal marginal.
\end{lemma}
\begin{proof}
Group the difference by the unique component containing the deleted cell. For each such component its exterior is summed exactly to the positive masked state given by Lemma~\ref{lem:glue}. The terminal footprints of the two factors are disjoint. If the component misses all measured or retained cells, its trace is zero, so its term vanishes. Otherwise it has at least \(L\) vertices. Summing \eqref{eq:activity-bound} over rooted connected sets gives \eqref{eq:del}.
\end{proof}

To sample the next site, retain the previous observations at distance \(O(\log(n/\delta))\) in the tile plane, for a per-site parameter \(\delta>0\). Choose the distance so that \eqref{eq:screen} is at most \(\delta\). Delete a layer far enough before the end that the error accumulated on its at most \(n\) cells in \eqref{eq:del} is at most \(\delta\). A layer deleted in its entirety prepares the remaining suffix from the tracial product. If the initial boundary is nearer, retain that boundary and its source. Only \(O(\log(n/\delta))\) slabs remain. Now delete all cells outside a spatial buffer about the retained observation window. There are at most \(n\) times the retained number of slabs to delete. Taking buffer width \(O(\log(n/\delta))\) makes the sum of their errors at most \(\delta\). This produces a spatial box of side \(h=O(\log(n/\delta))\) with a positive physical masked law for the local joint likelihood. A direct density-matrix calculation on the box would cost exponential time in its area.

\subsection{A separator evaluator}

Bisect a box \(D\) across a median column or row perpendicular to its longer axis. Include that entire spatial cut in all retained time slabs. Let \(\lambda_D\) be its spatial length and \(D_1,D_2\) the two child boxes. When fully removed, the cut separates them even for diagonal same-layer edges. For any mask in the box and any tested terminal subset, fix the compatible family \(\mathcal F\) of components meeting the cut. The components entirely outside that family can occupy exactly the two child masks restricted by removal of the cut and \(N[\mathcal F]\). Their sums are physical child likelihoods \(f_1,f_2\). Thus the exact likelihood is
\begin{equation}
 f_D=\sum_{\mathcal F} g_{\mathcal F}\,f_1 f_2,\qquad
 g_{\mathcal F}=\prod_{G\in\mathcal F}g_G .
 \label{eq:sep}
\end{equation}
Within a summand the three factors use disjoint outcome coordinates, assigning the coordinates of the crossing family to its own factor and putting reference factors on all unused wires. This is valid on arbitrary allowed masks, with the same factorization after marginalization.

Write \(m(\mathcal F)=\sum_G|G|\). Each component of size \(j\) meeting the cut and reaching the terminal layer has a root on the cut in the last \(j\) layers, with at most \(\lambda_D j\) such root choices. The geometric rooted count gives
\begin{align}
 Z_D&=\sum_{\mathcal F}2^{m(\mathcal F)}\prod_{G\in\mathcal F}t^{|G|}
 \le \exp\left(\lambda_D\sum_{j\ge1} j(200t)^j\right)
 \le 2^{\lambda_D}.
 \label{eq:sep-sum}
\end{align}
This overcounts by allowing all subsets of the candidate components, regardless of compatibility.

Define \(H_D=\lambda_D+3+\max(H_{D_1},H_{D_2})\), with \(H_\varnothing=0\). Given an integer budget \(L\), return the reference density \(1\) if \(H_D-L\ge1\). Otherwise retain only families of volume \(m\le L\) in \eqref{eq:sep}, using budget \(L-m\) in \emph{each} child. Empty boxes have density one. This charges a crossing volume once on any root-to-leaf path. Inductively the error is at most \(2^{H_D-L}\) in \(L^1(q)\), and the computed density has norm at most three. At a fallback the error is at most two. Otherwise the omitted tail has norm at most \(2^{-L}Z_D\). If \(e_i\) are the two child errors, disjoint coordinates and the norm bounds give a product error at most \(3(e_1+e_2)\). Summing this error over retained families costs at most \(6\,2^{-L} Z_D\max_i 2^{H_{D_i}}\). Their sum with the tail is at most \(2^{H_D-L}\). In a nonfallback node this also gives the stated norm bound. In longest-side bisection the longest side shrinks by at least a factor of two every two nonempty steps, up to integer rounding. The sum of cut lengths and depth along any path are \(O(h)\). Thus \(H_D=O(h)\) and \(L=H_D+\ceil{\log_2(1/\delta)}\) suffices.

List the candidate connected sets from cut vertices in the last \(L\) layers by bounded-degree walks and deduplicate. Enumerate families by strictly increasing component indices, insisting on compatibility and the volume budget. For a constant \(K>200\),
\[
 \sum_{\mathcal F} K^{-m(\mathcal F)}
 \le \exp\!\left(\lambda_D\sum_{j\ge1}j(100/K)^j\right)
 \le \exp(C_1\lambda_D).
\]
The number of families enumerated at one node is at most \(K^L\exp(C_1\lambda_D)\). A truncated order-search visits only compatible prefixes and does at most a scan of the candidate list per prefix. That scanning overhead can instead be charged by precomputing compatible children for retained indexed prefixes, or bounded using the budget remaining after the prefix: candidates of size at most \(L-m\) are considered there by a size-indexed list. To see the direct counting bound for all scans, count a compatible prefix of volume \(m\) followed by one arbitrary eligible candidate of size \(j\le L-m\), not necessarily compatible, before its compatibility test. Both the prefix and the extra candidate have generating sums at \(K^{-1}\) bounded by \(\exp(C_2\lambda_D)\), so there are at most \(K^L\exp(C_2\lambda_D)\) such visits up to polynomial indexing overhead. The component table itself costs \(\exp(O((w^2+1)L))\) times polynomial work in description and precision. In the recursion, costs with a factor \(K'^{\,L-m}\) for either child, \(K'\ge K\), sum to \(K'^{\,L}\exp(C_1\lambda_D)\) times the maximum remaining geometric path factor. Induct over the tree, allowing a constant per level for the two children. It follows that evaluating one prefix likelihood costs
\begin{equation}
 \poly(B,L)\exp\big(O((w^2+1)(h+\log(1/\delta)))\big)
 \label{eq:sep-work}
\end{equation}
including the local propagation described next. In particular the exponent charges side and path budget. It does not charge the volume of the observation window.

\subsection{Numerical evaluation and sampling}

A component of size at most \(L\) can be evaluated by ordinary inclusion--exclusion on its cells. On each submask solve the actual master equation on at most \(w^2L\) sites, over at most \(L\) relevant slabs. There is no simulated time earlier than its first occupied cell. A component touching the actual source uses the specified product on that source. One starting later has tracial incoming wires. The number of subsets is at most \(2^L\).

For rational inputs an equal-length slab partition can be specified by the binary integer \(M=\max(1,\floor{\gamma T/(2S_0)})\) and its rational boundaries. Access the retained intervals directly by integer arithmetic. Truncating the original panel list to an interval and composing restrictions of its polynomials takes polynomial bit work in the supplied data and interval-index bits. In the retained domain the dimension of the Liouville matrix is at most \(4^{w^2L}\), and its integrated norm on one component is polynomial in \(L\) for fixed \(w,u,S_0,\alpha\). On a panel \([a,b']\) use
\[
 Q_0(x)=I,\qquad Q_{j+1}(x)=\int_a^x \mathcal L(v)Q_j(v)\,\dd v .
\]
The tail of \(\sum_jQ_j(b')\) is bounded by \(\sum_{j>d} M_0^j/j!\), where \(M_0\) is a certified bound on the integrated matrix norm. Factorial growth gives a sufficient \(d=O(M_0+\log(1/\eta))\) for norm error \(\eta\), with a larger absolute constant if needed. Each step is rational integration of a listed polynomial after multiplication of matrices. The degree grows at most linearly in \(d\) times the listed degree plus \(d\). One can use common rational denominators for the panels and their integrals, taking a product over the polynomially many integer integration divisors at each order. Their bit lengths are polynomial in the input bit length and order. Norm or dimension conversions use \(O(w^2L)\) further accuracy bits. The same procedure with the longer constant \(S_1\) applies to Theorem~\ref{thm:product}. For polynomial-precision parameters with slack, use rational approximations whose full integrated generator error and initial error cost at most the numerical budget. Their bit requirement grows only as \(O(B+\log(1/\eta))\) even if \(T\) is exponentially large. Propagation still uses only the truncated schedule. A fixed rational lower and upper bound on the rates suffices to enforce the chosen strict sufficient inequalities for these approximations.

If \(E\ne0\) is a one-qubit effect, \(E/(\Tr E/2)\) has norm at most two. Thus when evaluated by physical submasks a component's pointwise normalized likelihood is bounded by \(2^{(w^2+1)|G|}\). Treat \eqref{eq:sep} and its truncated recursion as an arithmetic formula. For a formula with \(F\) operations and leaves of magnitude at most \(U\ge2\), leaf approximation and arithmetic errors can be made at most a prescribed \(\delta\) at the root by using \(O(F\log(2U)+\log(F/\delta))\) guard bits. For example, the expanded tree and the addition/product inequalities give an amplification upper bound \(F(2U+2)^{2F+2}\) for input and intermediate errors below one. The formula length obeys \eqref{eq:sep-work} by the path counting. This gives pointwise error also bounded by \(\delta\) in \(L^1(q)\). No actual prefix mass appears in the work bound.

For a sampled nearby prefix \(z\), compute the joint approximate likelihood \(\widetilde f(z,a)\) for each next-site outcome \(a\). Use weights \(q_i(a)\max(0,\widetilde f(z,a))\) and normalize, with an arbitrary rule if their sum is zero. For a nonnegative unnormalized approximation \(\widetilde p(z,a)\) to a joint law \(p(z,a)\), its normalized rule \(r(a\mid z)\) satisfies
\[
 \sum_z p(z)\TV\big(p(\cdot\mid z),r(\cdot\mid z)\big)
 \le \sum_{z,a}|p(z,a)-\widetilde p(z,a)|.
\]
Indeed insert \(\widetilde p(z,a)\) between \(p(z,a)\) and \(p(z)r(a\mid z)\), and bound the discrepancy of the marginal masses by the first absolute sum. Apply this inequality after multiplying the evaluated weights by the common factor \(q_{B'}(z)\). Clipping reduces their absolute error. Round each normalized table with \(A_i\) listed outcomes using \(O(\log(A_i/\delta))\) random bits, by rounding its cumulative endpoints.

Order the sites and telescope the full law using hybrids with true past and approximate future. At each substitution, \eqref{eq:screen}, the crop bound, the integrated likelihood error and the table rounding cost \(O(\delta)\) in expected conditional TV. Taking \(\delta=\epsilon/(32n)\) with the individual bounds above, then summing, gives total variation at most \(\epsilon\). The number of likelihood calls is bounded by the number of supplied outcomes. All sizes \(L,h\) are \(O(\log(n/\epsilon))\) and \(w\) is fixed. This proves the polynomial bit bound and Theorem~\ref{thm:sampling}, including times too large to enumerate their slab indices.

\section{Loss of earlier writable information}
\label{sec:memory}

An earlier drive can create a correlated encoding across the entire array. We avoid imposing any product condition at the end of that drive. Instead we use both representations from the actual product launch, and delete the same later layer in each.

\begin{proof}[Proof of Theorem~\ref{thm:memory}]
Let \(x=\gamma t/2\) and \(a=100t_\circ\,2<1\). For \(x\ge3S_0\), place \(k=\floor{x/S_0}-1\) full \(S_0\)-slabs at the end, entirely in the common continuation. Use the first of those slabs as the cut. The prefix before the cut has exposure at least \(S_0\) in these units for either initial history and can be partitioned into slabs of sizes in \([S_0,2S_0]\). The common physical suffix after the cut is therefore exactly the same in the two expansions. Delete every cell in the cut layer, one at a time. Each component in the difference must reach the last layer and has volume at least \(k\). The normalized trace form of Lemma~\ref{lem:deletion} bounds the difference from the output with the whole layer deleted by \(na^k/(1-a)\) in trace norm. That output is the suffix from the tracial product because every wire at the cut was projected to the vacuum. It is independent of the earlier drive. The triangle inequality for the two histories and the factor \(1/2\) give \eqref{eq:memory-head}. For instance take \(c=-\log(a)/(2S_0)\) and \(C=2a^{-3}/(1-a)\) to cover the small-exposure regime as well.

For the injection claim call the \(q\) occupied input sites \(Q\) and the reference \(E\). Expand a normalized joint state as
\[
 \rho_{QE}=2^{-q}\sum_{P\in\{I,X,Y,Z\}^{\otimes q}}P\otimes T_P,\qquad
 T_P=\Tr_Q[(P\otimes I_E)\rho_{QE}].
\]
The coefficients satisfy \(\|T_P\|_1\le1\) by trace duality, and \(T_I=\rho_E\). Each term's relative array input factors across sites. On injected sites the Pauli factors have normalized Schatten \(1\)- and \(2\)-norm one, and on other sites the initial relative bath product has norm at most two per tile. In particular the full-slab bound and the proof of \eqref{eq:activity-bound} apply to its open components. The complementary masked map in the deletion formula acts on a product of signed boundary factors of normalized trace norm one. Its output trace norm is at most one by complete trace-norm contraction, which suffices in place of positivity. The factor on \(E\) has norm at most one. Summing the resulting deletion bound over the at most \(4^q\) terms proves the claimed state comparison for \(x\ge3S_0\). In the deleted channel every input is traced, so only \(P=I\) remains and the state factors with \(\rho_E\). The trivial bound one covers shorter durations. No packing restriction on \(Q\) was used. A write may propagate this injected input arbitrarily before the common continuation.
\end{proof}

An arbitrary terminal quantum decoder is a channel and can only decrease the distances. If one injected qubit initially forms a Bell pair with its reference, the Bell overlap after any decoded one-qubit output is at most
\[
 \frac14+\min\{1,4Cn\,e^{-c\gamma t}\}.
\]
The \(1/4\) is the overlap of any product of the decoded state and the tracial reference with a Bell state. For a promised equiprobable classical bit encoded by two earlier bath-start drives, the optimal decoding success is at most \(1/2+\tfrac12\min(1,Cn e^{-c\gamma t})\). Thus a fixed signal stored for duration proportional to the desired computation length would need exponentially many spins in that duration under this sufficient loss theorem. A logarithmic bound in \(n\) applies to a fixed number of locally supplied input qubits. For an arbitrary externally prepared distributed state, Appendix~\ref{app:source} gives a distinct size-dependent cutoff.

The same equation \eqref{eq:hot} certified both this temporal deletion and the spatial sampling estimates. Consequently a bath-start family in this sufficient domain cannot have a \(\BQP\)-hard full record at fixed TV accuracy unless \(\BQP=\BPP\). The implication uses Theorem~\ref{thm:sampling}. A bound of the form \eqref{eq:memory-head} only reduces the time interval that matters. Even a short terminal portion can retain extensive spatial information about its chosen Hamiltonian.

\section{Computing with continuously refreshed ancillas}
\label{sec:computation}

The polarized bath gives every idle spin a small known bias. We first concentrate it into one physical blank. We then arrange many such refrigerators so that the route to each new blank stays short while a used refrigerator returns to its thermal product. The only renewed resource is the given bath.

\subsection{A refrigerator at the linear scale}

\begin{proposition}[Physical blank preparation]\label{prop:fridge}
For any fixed \(0<e<1/2\) there exist effective constants \(b_0,c_e,C_e>0\) such that
\[
 0<b\le b_0,\qquad (1+\alpha)\gamma/J\le c_e b
\]
permit a prescribed bounded-strength nearest-neighbour schedule on an isolated square of side at most \(C_e/b\). Starting in the bath product, its designated output has overlap at least \(1-e\) with \(|0\rangle\) within \(C_e/(Jb)\) physical time. Thermal dissipation acts at all sites during all pulses.
\end{proposition}

The proof is in Appendix~\ref{app:refrigerator}. The construction keeps a quantized score, or conditional average of the sum of input \(Z\) spins, on each block. At each scale it reversibly groups nine child words into equal-size bins in score order. Passing only a majority bit would lose a fixed fraction of the variance at each scale. Passing more score bits in the middle of the hierarchy makes the total variance loss summable. Fewer retained bits near the largest scales keep the transport and waiting exposure linear in the side of the square. The proof controls noise during all gates by comparing relative Hilbert norms of the conditioned branches. This estimate is needed even for a rare bad branch: an absolute order-one perturbation there would overwhelm the weak signal at early scales.

\begin{proposition}[Resource converse for a physical blank]\label{prop:resource}
Fix a target overlap \(1/2+\delta_0\) with \(|0\rangle\), where \(\delta_0>0\) is constant. For \(0<|b|\le1/4\), a bath-start schedule preparing that target on one site requires \(\Omega_{\delta_0}(|b|^{-2})\) array sites and, as \(b\to0\), time \(\Omega_{R,\delta_0}(1/(J|b|))\). These lower bounds are uniform in finite \(\alpha\ge1/2\). They concern a localized physical blank, with continuously exposed sites and the specified initial state.
\end{proposition}

Appendix~\ref{app:refrigerator} derives the relative-entropy budget giving the area bound. Truncation to a light cone then gives the time bound. The matching powers for an isolated blank do not assert a matching space bound for an entire encoded computer.

\subsection{Reusing banks with short routes}

Let \(\vartheta=1+\alpha\). Start with a nearest-neighbour one-dimensional circuit, with RESTART, SWAP, unitary gates, and idle locations. RESTART means discard the old wire and insert \(|0\rangle\). A fixed geometric threshold construction for these abstract operations is specified below. A bottom location involves at most a fixed number of consecutive virtual wires. A macro tick has time \(t_* = p/(\vartheta\gamma)\), with a small fixed \(p>0\).

Lay out a strip per bottom wire. Each strip has two columns of \(K/2\) square banks (\(K\) even), with bank side \(L=O_e(b^{-1})\). Leave vertical corridors next to the banks, horizontal lanes between rows, and short connectors to the corner output of each bank. A representative of the wire lies on the corridor adjacent to the bank of the current row. Its route visits the first column in one direction and the second in reverse, crossing between columns only at the ends. Every wire moves one position along this same cycle per tick. Thus all adjacent wires occupy the same row in neighbouring strips and remain separated by \(O(L)\), independently of \(K\). Motion to the next position, delivery from a bank, and bringing a fixed number of neighbouring wire tokens together all use \(O(L)\) nearest-neighbour swaps. A single strip occupies \(O(KL^2)\) sites. Figure~\ref{fig:banks} illustrates one visit.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \foreach \x in {0,4.2,8.4} {
   \draw[gray!60,rounded corners=2pt] (\x,0) rectangle ++(3.55,3.08);
   \foreach \y in {.39,1.19,1.99} {
     \filldraw[fill=RoyalBlue!8,draw=RoyalBlue!40] (\x+.52,\y) rectangle ++(.77,.55);
     \filldraw[fill=RoyalBlue!8,draw=RoyalBlue!40] (\x+2.25,\y) rectangle ++(.77,.55);
   }
   \draw[gray!75,->] (\x+.23,.46)--(\x+.23,2.75)--(\x+3.28,2.75)
     --(\x+3.28,.29)--(\x+.23,.29);
   \fill[ForestGreen!85!black] (\x+.23,1.82) circle (.075);
   \draw[ForestGreen!75!black,thick] (\x+.24,1.82)--(\x+.62,1.82)--(\x+.62,1.67);
 }
 \draw[ForestGreen!75!black,thick,<->] (.24,1.82)--(4.42,1.82);
 \draw[ForestGreen!75!black,thick,<->] (4.44,1.82)--(8.62,1.82);
 \node at (5.96,-.34) {Synchronized representatives at the current row};
\end{tikzpicture}
\caption{Two-column bank cycles in three wire strips. Representatives move in phase. A horizontal gate uses only its participating strips, and bank delivery uses the nearby connector. Other banks remain isolated to refresh. Geometry is schematic.}
\label{fig:banks}
\end{figure}

Intermediate corridor slots may be dirty. On a path \(v_0,\ldots,v_d\), the sweep of swaps along the path followed by its reverse without the last swap exchanges only the endpoints. This implements exact routing and restores middle tensor factors in the ideal comparison. Adjacent virtual gates have disjoint physical corridors if their wire supports are disjoint. Schedule fixed sequential phases in each tick for the subgates, bank deliveries and advancing the representatives. Before its first use a bank is still in its bath product. Between successive contacts it has no applied Hamiltonian terms and idles for at least \((K-1)t_*\). If a contact is skipped the isolation only lengthens.

\subsection{Exact wash and a bound on faults at specified locations}

An idle is \(\Lambda_T\) on one qubit with Bloch factors \(e^{-\Gamma_2T}\) in \(X,Y\) and \(e^{-\gamma T}\) in \(Z\), plus the stationary affine term. Its normalized Choi difference from \(\cR_{\tau_b}\) has operator norm at most
\[
 \frac{(1+|b|)e^{-\gamma T}+2e^{-\Gamma_2T}}4
 \le e^{-\gamma T/2}
 \qquad (|b|\le1/2).
\]
This follows by expanding the Choi matrix in Pauli products. The normalized Choi of \(\cR_{\tau_b}\) has minimum eigenvalue at least \(1/8\). Thus for \(\nu=8e^{-\gamma T/2}<1\) the idle has the \emph{exact} decomposition
\[
 \Lambda_T=(1-\nu)\cR_{\tau_b}+\nu\Psi_T
\]
with \(\Psi_T\) CPTP. Tensor the decomposition within an isolated bank. Choosing an isolation time of at least \(2\gamma^{-1}\log(8L^2/v)\) makes the probability of any residual term there at most \(v\). Complete reset removes all correlations including with a reference. The analysis flags on disjoint wash windows are independent and have input-independent probabilities. Nothing is read or selected by the device. It is enough to take even
\begin{equation}
 K\ \ge\ 1+\frac{2\vartheta}{p}\log(8L^2/v).
 \label{eq:K-banks}
\end{equation}

Fix all wash flags. Mark the two contacts bounding any incompletely washed interval. If a wash succeeds, we may put its fresh product at the start of the next use and trace the previous contact's bank immediately after that contact. Bank evolution in between is isolated, so these changes preserve the computational marginal. The final bank garbage can be traced directly. These rearrangements give, at an unmarked restart, a completely independent incoming product and a discarded outgoing bank. At a marked contact retain the actual conditional CPTP maps on that location's live factors and shared environment. This includes arbitrary correlations across uses of the bank.

For an unmarked location make an ideal comparison by removing the dissipator on a deterministic guard. At each time the guard consists of the live and waiting data factors and both endpoints of a pulse involving their routed movement. It also protects the cooled output from completion of cooling through delivery. Its width at any time is bounded by a code-dependent constant \(g_0\), though the route length is \(O(L)\). Suppressing noise on both endpoints of a guarded pulse makes its ideal net swap exact, so the live factor can be relabelled after each swap. Environment-only noise while the live factor is held elsewhere acts solely on untracked factors. Duhamel, using contractivity of the two physical comparison propagators and
\[
  \|\mathcal L_b\|_\diamond\le2\gamma+\gamma(\alpha-1/2)\le 2\vartheta\gamma ,
\]
costs at most \(2g_0p\) in diamond norm. The compressor remains noisy in both comparisons. At a shielded restart, exact delivery puts its cooled one-spin state on the data factor and puts the old data into the discarded bank. After tracing the rest of the bank, the new spin is independent of the reused slots and of the reference. Replacing that cooled state by \(|0\rangle\langle0|\) costs at most \(2\sqrt e\) in diamond norm by the overlap guarantee. Thus at a good macro-location the ideal map \(G_j\) implements the intended data operation and harmless environment handling, and its actual map \(N_j\) differs by at most \(\eta_g=C_g p+2\sqrt e\), with \(C_g=2g_0\) or any larger fixed routing bound. A marked location touches no other active factors outside its allotted virtual support.

At an unmarked location write \(N_j=G_j+B_j\), with \(B_j=N_j-G_j\). At a marked one take \(G_j=0\) and \(B_j=N_j\). A path is one choice of summand at each location. For a specified set \(S\) of locations, the sum over all paths using \(B_j\) on \(S\) places \(N_j\) everywhere else. If \(W\) is the marked set, its conditional diamond norm is at most \(\eta_g^{|S\setminus W|}\), with the intervening environment maps left in time order. To force a subset \(A\subset S\) marked, each member has at most two wash hazards, and any witness for all of \(A\) uses at least \(|A|/2\) distinct failed washes. Hence \(\prob(A\subset W)\le(2\sqrt v)^{|A|}\). Averaging and expanding over subsets yields the inclusive estimate
\begin{equation}
 \left\|\text{sum of paths faulty on }S\right\|_\diamond
 \le \sum_{A\subset S}\eta_g^{|S|-|A|}\prob(A\subset W)
 \le \eta_0^{|S|},\qquad \eta_0=C_g p+2\sqrt e+2\sqrt v.
 \label{eq:inclusive}
\end{equation}
In the middle expression the term \(A=S\cap W\) supplies the original bound at fixed \(W\), and the others only enlarge it. This calculation treats simultaneous thermal noise and coherent pulse faults without modelling the latter as independent Pauli errors.

\subsection{Threshold, resource choices and hardness}

We use the deterministic part of Aharonov and Ben-Or's geometric concatenation construction \cite[Theorems 4 and 13, Lemmas 8--9]{AB}. Its hypotheses are a fixed CSS computation code with correction capacity exceeding the fault spread, a fixed nearest-neighbour gate stencil on a line including RESTART and SWAP, and a recursively sparse set of faulty locations, with arbitrary operations supported on those data locations and a shared environment as in their Section 2.10. The geometric replacement increases the spread by a fixed factor and uses fixed-size working periods (rectangles) and disjoint nested subdivisions. The children of each rectangle are previous-level locations. There are fixed integers \(A_0,s_*\) with at most \(A_0\) children and \(s_*\ge2\) bad children required for a bad parent. On recursively sparse faults the encoded computation with known preparations, coherent correction and terminal product readout with recursive decoding gives the ideal output law. In their construction initialized blanks occur at preparation locations, and the readout decoder on classical outcomes uses the code's classical decoding of the computational basis. We import this geometric gate and support construction, not a noise probability for our locations. Section~\ref{app:interface} records the reference extension and a coherent interface to an unknown qubit.

For completeness the signed counting argument is as follows. The indicator that at least \(s_*\) children are bad equals the sum over prescribed subsets of bad children of size \(j\ge s_*\) with coefficients \((-1)^{j-s_*}\binom{j-1}{s_*-1}\). For exactly \(m\) bad children this is the binomial inversion of \({\bf1}_{m\ge s_*}\). Multiply such identities on disjoint ancestor rectangles. By \eqref{eq:inclusive}, induction bounds the inclusive norm at depth \(h+1\) by the recursion
\begin{equation}
 \eta_{h+1}
 = \sum_{j=s_*}^{A_0}\binom{A_0}{j}\binom{j-1}{s_*-1}\eta_h^j
 \le \binom{A_0}{s_*}\eta_h^{s_*}e^{(A_0-s_*)\eta_h}.
 \label{eq:threshold}
\end{equation}
The inequality follows from \(\binom{j-1}{s_*-1}\le\binom j{s_*}\) and the binomial formula. Products of the inclusive bounds are valid on disjoint bottom leaves even when their time slots interleave. The argument is the disjoint-rectangle algebra of Aliferis, Gottesman and Preskill \cite[Section 11.2, Lemmas 7--9]{AGP}. It applies to diamond norms of sums of signed maps. At the top, the contribution from paths with any bad rectangle among \(V\) ideal locations has norm at most \((1+\eta_h)^V-1\le e^{V\eta_h}-1\).

To apply the deterministic theorem, at fixed flags expand each good path's signed factors \(N_j-G_j\) into its two genuine CPTP alternatives. The marked terms are themselves CPTP. Every expanded path is faulted on a subset of the recursively sparse locations and has the ideal decoded law, including its full joint dependencies. Averaging and restoring the signs gives a scalar multiple of that law. The scalar differs from one by at most the norm of the bad sum because the complete physical law is normalized. The TV error is therefore at most \(e^{V\eta_h}-1\). Known blank inputs are created by the same RESTARTs as the other ancillas. At no point do the physical flags enter the readout or compile a conditional operation.

Here are sufficient constant choices. Take \(\eta_*=(4\cdot 6^{A_0})^{-1}\), \(p=\eta_*/(4C_g)\) and \(e=v=(\eta_*/16)^2\). They give \(\eta_0\le\eta_*/2\). For \(\eta_h\le\eta_*\), \eqref{eq:threshold} is bounded by \(6^{A_0}\eta_h^2\). This yields \(\eta_h\le 6^{-A_0}(6^{A_0}\eta_0)^{2^h}\) and \(h=O(\log\log(2+V/\epsilon))\) is sufficient. Choose a constant \(C_{\rm route}\) such that the active pulses of one tick, including the refrigerator, its delivery, gate routing and advance, take at most \(C_{\rm route}/(Jb)\) using strictly less than the full allowed incident strength. It is computed from Proposition~\ref{prop:fridge} and the fixed routing stencil. A sufficient hard-side constant is
\begin{equation}
 c_{\rm FT}=\min\{c_e,\ p/(2C_{\rm route}),\ 1\},
 \label{eq:choose-hard}
\end{equation}
where \(c_e\) is for that fixed blank target and strength margin. Use its \(b_0\), decreased to at most \(1/4\). These are constructive choices with very conservative constants. They do not use a measured threshold. An arbitrary ideal circuit is first routed onto a line, at polynomial overhead, and then encoded. For each bottom wire \eqref{eq:K-banks} gives \(O(\vartheta\log(2/b))\) banks of side \(O(b^{-1})\). Each tick is \(p/(\vartheta\gamma)\). This yields \eqref{eq:running} with separate charges for occupied banks, transport, idles, preparations, correction and terminal decoding. If a populated square rather than a subset is required, the area including unused spectators is \(O(L^2(N_{\rm FT}+K)^2)\).

The ideal pulses are calculated from finite gate matrices and the reversible word permutations in Appendix~\ref{app:refrigerator}. Rational panel endpoints can be fixed first with amplitude slack. For \(G\) printed pulses use an integrated Hamiltonian error budget of order \(\epsilon/G\) per pulse. The full evolution differs in half diamond norm by at most \(\int\|H(t)-\widetilde H(t)\|\dd t\) by Duhamel. Thus polynomial-bit preparation and control specifications suffice (including \(O(\log(G/\epsilon))\) accuracy bits at fixed bath parameters). The theorem uses calibrated parameters as in Section~\ref{sec:model}. An exactly rational fixed choice suffices for hardness. An initial idle can also prepare an approximate bath product from a rational tracial product within \(n|b|e^{-\gamma T}/2\), if a bath-start flag is unavailable.

Finally, amplify a \(\BQP\) decision circuit to output success at least \(0.99\), and budget at most \(0.02\) TV for compilation and terminal decoding. A \(0.1\)-TV sample of the entire physical record would give bounded-error classical decision after the same efficient decoder. An initial idle of any needed duration is one panel and leaves the bath product invariant. Thus a sampler promised only beyond an arbitrary fixed exposure onset has the same consequence. This completes Theorem~\ref{thm:ft}.

\section{Separating stored information from the new readout}
\label{sec:examples}

\subsection{Erasure followed by a hard computation}

An idle interval permits an exact test of whether any earlier quantum information can still be entangled with its reference. With \(s=\gamma t\) let \(z=e^{-s}\) and \(x=e^{-\alpha s}\). The channel sends all transverse components by \(x\) and the longitudinal component \(r_z\) to \(zr_z+(1-z)b\). In the partial transpose of the normalized Choi matrix, only one \(2\times2\) block can fail positivity. Up to an overall common factor its diagonal entries are \(\tfrac12(1-b)(1-z),\tfrac12(1+b)(1-z)\) and its off-diagonal entry is \(x\). The other two entries are nonnegative idle transition probabilities. The Choi criterion for entanglement breaking \cite[Theorem 4]{HSR} and the two-qubit partial-transpose criterion \cite[Theorem 3]{HHH} therefore give the exact test
\begin{equation}
 e^{-\alpha s}\le \frac{\sqrt{1-b^2}}2(1-e^{-s}).
 \label{eq:PPT}
\end{equation}
For \(|b|\le1/2\) and all \(\alpha\ge1/2\), \(s=2\) already satisfies it. Tensoring these local measure-and-prepare maps breaks the old array's entanglement with \emph{any} external system, irrespective of its original distributed encoding. A subsequent channel on the array alone cannot recreate that entanglement. This is the property of the specified idle schedule.

At parameters satisfying \eqref{eq:hard}, follow the idle by the compiled circuit from Theorem~\ref{thm:ft}. For a bath start, the idle has left the state unchanged, and the subsequent full image is still hard to sample within constant TV under \(\BQP\ne\BPP\). If starting from an arbitrary previously used array, the idle can also supply a fresh approximate bath product: the one-site half-diamond upper bound \((2x+(1+|b|)z)/2\) follows from the Pauli expansion about \(\cR_{\tau_b}\). Each map \(A\mapsto\Tr(PA)Q/2\) for single-spin Pauli letters has diamond norm one. Tensor telescoping gives full error at most \(2n e^{-\min(1,\alpha)s}\) from thermal replacement. An idle of \(O(\log(n/\epsilon))\) exposure gives accuracy for the new launch even on old reference-entangled inputs. The extra idle is unnecessary for a bath-product launch.

At those same high-side parameters another prescribed drive can retain a previously written logical bit: prepare and protect either logical input, then run common fault-tolerant identity periods before reading it. Arbitrarily long delays with fixed error are possible at growing code size. The coherent physical-qubit version holds in the subwindow of Proposition~\ref{prop:bare}. Thus the idle observation supplies no claim about what every continuation does at those parameters. The drive which computes the new answer uses its program couplings and the renewed bath purity, and does not recover the earlier unknown qubit.

\paragraph{A collective decision on the hard side.}
Take a circuit \(C\) with output bit \(o\) of one-probability \(p\) on its all-zero input, and an additional probe in \(|0\rangle\). Apply \(C\), a controlled flip from \(o\) to the probe, and then \(C^\dagger\) on the original array. With \(\Pi_{o,0}\) the projector onto \(o=0\), the return amplitude of all spins to zero is \(\langle0^k|C^\dagger\Pi_{o,0}C|0^k\rangle=1-p\) for \(k\) original wires. The complete return probability is \((1-p)^2\). A promise of \(p\le0.01\) or \(p\ge0.99\) gives return probability at least \(0.9801\) or at most \(0.0001\). Compiling all three pieces preserves the decision even after \(0.02\) logical implementation error and \(0.1\) TV sampling error. Twenty independent decoded records suffice for error below \(1\%\) on a midpoint test by Hoeffding's bound. The drive does not time-reverse its physical bath. This is an encoded family of programmable echoes, with hardness based on arbitrary compiled circuits.

\subsection{A finite interacting magnet with a classically reproducible signal}

The following model isolates a different physical decision. On a \(16\times16\) open array, drive one checkerboard sublattice \(A\) transversely and keep the other sublattice \(L\) longitudinal. Write \(h=g=1\) in fixed frequency units and use \(\gamma=1/4\), \(\Gamma_2=1/8\), \(b=1/8\), and \(T=1\). Choose the Hamiltonian
\begin{equation}
 H_\varsigma=h\sum_{a\in A}X_a+
       \varsigma g\sum_{a\in A,\,j\sim a} c_{aj}Z_a Z_j,\qquad
 c_{aj}=\begin{cases}+1&\text{horizontal},\\-1&\text{vertical},\end{cases}
 \qquad \varsigma\in\{-1,1\}.
 \label{eq:checker}
\end{equation}
Use all four neighbours of an interior target and one horizontal and one vertical neighbour for a boundary target (of two choices on an axis use the one toward the nearer end, with ties fixed by coordinate order). This is a connected array with 452 bonds. The incident norm bound is \(J=5\). All of the terms in \eqref{eq:checker} act throughout the quench, and the \(X\)-field does not commute with the \(ZZ\) couplings. Start in the bath product. Measure \(X\) on \(A\) and \(Z\) on \(L\), with an independent \(1/128\) assignment flip on every reported bit.

The target decision is the sign of the conditional transverse response. At an interior site \(a\) let \(D_a=(Z_E+Z_W-Z_N-Z_S)/4\), where the letters label its four neighbours. The statistic is \(X_aD_a\). For both drives the one-site distributions are identical, even after the assignment errors. The \(Z\) sites remain at their bath means. Swapping the two horizontal with the two vertical path variables reverses the detuning on each target, which keeps its one-site \(X\) mean zero. Reversing the drive sign flips the conditioned \(X\) mean for every given collection of paths. Appendix~\ref{app:finite} proves that the full correlation distinguishes the drives, with the following values.

\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Quantity & \(\varsigma=+1\) & \(\varsigma=-1\)\\
\midrule
Predicted assigned mean of \(X_aD_a\) & \(+0.01907628\) & \(-0.01907628\)\\
Sample mean, 2,000 software images per sign & \(+0.02273438\) & \(-0.01698438\)\\
Time to draw the software images & \(10.149\ {\rm s}\) & \(8.875\ {\rm s}\)\\
\bottomrule
\end{tabular}
\end{center}

These timings are for a full-record classical implementation on one host, using system random bits and reusing \(4.792\) s of precomputed tables. They average \(4.756\) ms per full image without those tables or \(5.954\) ms per image including them, for this batch. The per-record TV certificate is below \(2.39\,10^{-7}\) under the stated model. The timings exclude physical model acquisition and a matched quantum execution. For the sign alone, a deterministic 64-coordinate calculation already gives a stronger classical baseline than Monte Carlo. Using sixteen disjoint stars per image, a sufficient ideal experiment budget is 1,582 independent images for 99\% confidence.

These parameters lie outside the general hot sufficient test. Two special properties certify the example. First, block diagonality on the longitudinal sublattice permits exact shared classical paths for those sites. Conditional on a path, distinct quantum sites propagate individually. That identity is exact for the \emph{joint} output, and different targets must share a neighbouring path when they touch the same spin. Second, a common continuation obeying the same Hamiltonian structure, with exposure 48 at the listed rates, has full channel half-diamond distance below \(3.61\,10^{-5}\) from a drive-dependent replacer. This latter statement permits arbitrary prior distributed entanglement and does not require a product launch. The proof is in Appendix~\ref{app:finite}. To display both effects in one schedule, idle for exposure 47.75 and then use the final 0.25-exposure quench. The idle preserves the bath input and the collective response still distinguishes the signs. An equilibrium product sample gives zero response. Any earlier Bell half has decoded overlap at most \(0.250037\). The erasure guarantee concerns that family of common continuations. It does not assert unrestricted-control erasure at \(b=1/8\), \(r=1/20\).

Site-resolved correlation measurements in a two-dimensional Ising magnet with over 200 atoms provide an experimental analogue of this type of question \cite{Guardado}. The initial states, controls, axes and dissipation in that experiment differ. The thermal array parameters and its assignment channel here are supplied model inputs. If comparing with a calibrated direct simulator, the idle can be omitted for reproducing the bath-start sign experiment. A quantum acquisition rate from a different circuit or array, such as the timings in \cite{Yan}, is not a matched benchmark. For \(K\) independent images at certified accuracy, a time crossover would require \(K(t_Q-t_C)>P+A_C-A_Q\), where \(P\) is classical preprocessing, \(t_Q,t_C\) are matched per-image times, and \(A_Q,A_C\) charge setup, model acquisition and validation on the respective routes. No measured crossover is asserted.

\section{Scope and comparison with prior results}
\label{sec:discussion}

\paragraph{Continuous noisy dynamics and refrigerators.}
Trivedi and Cirac's formal Theorem 2 \cite{TrivediCirac} gives weak-simulation hardness in spatial dimension at least two for a continuous Hamiltonian with noise from their positive point channels in Eq.~(4), below a channel-dependent threshold. Exact biased replacement is in that class by taking the two POVM elements \((1+b)I/2\) and \((1-b)I/2\) and preparing the corresponding \(Z\) eigenstates. Their construction includes a protected one-dimensional circuit, cooling and transport through noisy SWAPs. This already supplies the qualitative conclusion for replacement. The sufficient rate in \eqref{eq:hard} has explicit linear bias dependence and includes the endpoint where the point-channel representation fails. The score retained across scales, the conditional estimate during simultaneous noise and the moving reuse proof provide the extra operations here.

Ben-Or, Gottesman and Hassidim \cite{BOGH} distinguish quantum computational lifetimes under unital, dephasing and nonunital memoryless noise without a continuous fresh-ancilla supply. Their refrigerator supplies the basic method of exploiting a nontracial fixed point. Reversible entropy concentration from a weakly polarized product is also established in \cite{SchulmanVazirani}. Shtanko and Sharma \cite[Section 2.4, formal Theorem 1]{ShtankoSharma} use a contracting single-site channel \(\mathcal N\) between layers, with purity \(\sqrt{2\Tr[(\sigma^*)^2]-1}\) of its fixed state and noise strength \(\|\mathcal N-\id\|_\diamond\). For fixed dimension \(d\) a sufficient strength scales as that purity to the power \(\mu/d\) for \(\mu>\log 3/\log(3/2)\). Their reset construction uses an independent randomized twirl. In the present physical pulses the driven dissipation does not factor into an ideal gate followed by local applications of \(\mathcal N\). The thermal Choi wash and the guard comparison allow a fixed schedule in the simultaneous model.

\paragraph{Joint sampling by localization.}
Nelson et al.\ \cite[Proposition 2.2 and Theorem 2.3]{NelsonEtAl} give a polynomial-time full sampler for local digital circuits after a constant depth onset at fixed depolarization, using a polymer representation and control of log-likelihoods. This is a close precedent for the statistical-mechanics representation. With weak nonzero bias the relative likelihood of an all-up tile can grow like \((1+b(1-e^{-s}))^{w^2}\) in an idle exact reset experiment from the tracial product. Uniform bounds of the unital log-likelihood kind do not follow at the linear bias scale. The two-replica estimate \eqref{eq:screen} controls the integrated conditional error, and the separator recursion \eqref{eq:sep} gives a polynomial evaluator in two dimensions even when the retained neighbourhood has area of order \(\log^2(n/\epsilon)\). Lee et al.\ \cite[Theorem 2]{LeeEtAl} and Zhang et al.\ \cite[Theorem 1]{ZhangEtAl} already use approximate Markov structure to reduce digital-circuit sampling to local conditionals. Their hypotheses and contraction costs differ from the signed physical masks and their separating cut here. Our propagation estimate uses the multiple-commutator bounds of \cite{MYLZ}, and the arbitrary-source smoothing uses the unital qubit hypercontractivity of \cite{King}. These imported operations are identified in the appendices.

\paragraph{Thermal states with different reservoirs.}
Bergamaschi, Chen and Liu \cite[Theorems 9.1 and 10.1]{BCL} give rapidly thermalizing, fixed-temperature commuting Hamiltonian families with conditionally hard computational-basis readout, and an efficiently preparable Gibbs resource that is universal with adaptive local measurements. For example Theorem 9.1 has \(O(L)\)-local interactions and a Davies mixing bound of \(\exp(O(L\log^{1/L}n))\), with constant-TV hardness under their Conjecture 1. Their bath operators and transition frequencies are chosen for the Hamiltonian. This is a precedent for coexistence of rapid state preparation and hard readout. The bath in \eqref{eq:model} instead has fixed independent bare-spin jumps under arbitrary controls, and the readout is a single nonadaptive layer. Results about high-temperature separable or efficiently preparable Gibbs states \cite{BakshiEtAl} concern Gibbs ensembles of specified Hamiltonians. They do not by themselves sample a transient state under \eqref{eq:model}.

\paragraph{What the bounds establish.}
At fixed \(\Gamma_2/\gamma\) and small \(\gamma/J\), both sufficient polarization scales are linear in \(\gamma/J\). Temperature enters through the stationary bias of the bare spin at its specified gap, whereas noise and control enter through the ratio of replenishment and decoherence to the available interaction strength. Changing temperature can also change those rates. The results establish a joint sampleability and write-loss region at one end, and a protected computational region at the other. They leave open the location and form of a threshold between the sufficient constants, whether there is a distinct regime in between, and whether general product sources admit a size-independent onset at the full linear scale. The erased past and the newest spatial correlations are distinct mathematical objects.

The proofs take the local Markov generator and the control specification as inputs. For comparing two certified bath-start models over a long run, one can apply temporal deletion to both, and compare only the last \(O(\gamma^{-1}\log(n/\epsilon))\) time interval starting in the common tracial product, using the smaller decay rate of the two if they differ. Within that interval, Duhamel bounds half-diamond error by the integrated differences of local interaction norms and of the three Lindblad rates, using \(\|\mathcal D[L]\|_\diamond\le2\|L\|^2\). Product detector discrepancies can then be charged sitewise. This supplies a sufficient numerical error budget once the model is specified. Establishing that a given laboratory array has such dynamics, measuring cooling and control costs, and comparing throughput to a calibrated active machine are separate tasks.

\section*{Acknowledgements and AI use}

AI was used to develop and review the mathematical ideas, constructions, and proofs. GPT-6.2 Sol prepared and checked this manuscript. Human input was minimal and consisted primarily of setting the research objectives and providing occasional feedback.

\appendix
\section{Small insertions for simultaneous thermal evolution}
\label{app:slabs}

We prove the estimates used in Lemma~\ref{lem:glue}. Except where exact replacement is stated separately, elapsed slab time is measured in units \(\gamma/2\). Write \(W=\sum_i(1-\Pi_i)\), where \(\Pi_i=|I)(I|\) on the Pauli Hilbert space of site \(i\). Thus \(W\) counts the weight of a Pauli word. Bath bias is \(\xi=2b\) in the generator in these units. A separate complex variable \(\xi_j\) may be used on each tile for analytic estimates.

\subsection{The exact Hilbert-space representation}

The cold generator is diagonal in the orthonormal basis \(I,X,Y,Z\), with eigenvalues \(0,-2\alpha,-2\alpha,-2\) per site. The extra bias term is \(\xi |Z)(I|\). At minimal transverse damping the map \(M_b=\id+\mathcal L_b/\gamma\) sends
\[
 I\mapsto I+bZ,\qquad Z\mapsto0,\qquad X\mapsto X/2,\qquad Y\mapsto Y/2 .
\]
This is not generally a physical channel. Given a three-dimensional auxiliary Hilbert space with basis \(0,1,2\), fix \(|I,0)\), exchange \(|Z,0)\) with \(|I,1)\), and rotate each \((|P,0),|P,2))\) plane for \(P=X,Y\) with cosine \(1/2\). Fix the other basis vectors. The resulting unitary \(U_0\) satisfies
\begin{equation}
 M_b=(I\otimes\langle0|)U_0(I\otimes(|0\rangle+b|1\rangle)).
 \label{eq:dilation}
\end{equation}
This identity holds for complex \(b\). In each trajectory, insert an independent such map at rate \(\gamma\) in physical time, together with unitary \(Z\) conjugations at rate \((\Gamma_2-\gamma/2)/2\). Interleave the true time-ordered Hamiltonian. The ordered jump expansion gives exactly \eqref{eq:model}, including in the presence of prescribed intermediate linear checkpoint maps. Each formal jump preserves trace and need not preserve positivity. The masked process after averaging is the physical CPTP process. The auxiliary mode in \eqref{eq:dilation} is a Hilbert-space proof device.

There is an obstruction to replacing this argument by physical finite-rate Poisson reset events. At \(\alpha=1/2\) the corner block of the unnormalized Choi matrix of \(\id+\mathcal L_b/\nu\) has determinant
\[
 (1-(1-b)\gamma/(2\nu))(1-(1+b)\gamma/(2\nu))-(1-\gamma/(2\nu))^2
 =-\frac{b^2\gamma^2}{4\nu^2}.
\]
For \(b\ne0\) this precludes any such CPTP kick at finite rate \(\nu\). At \(\alpha=1\) use the physical reset-clock dilation by local SWAPs with independent biased spins. In normalized Hilbert space their input relative density is \(I+bZ\), their output trace is the vacuum bra, and every SWAP fixes the vacuum. This gives the stronger exact-replacement constants in Theorem~\ref{thm:sampling} using \(\gamma\) as the time unit, \(\xi=b\), \(u=\max(1,J/\gamma)\), and fewer biased arrivals.

\subsection{High-weight decay and analytic bias extraction}

Set
\[
 k_R=(2R+1)^2,\quad a_0=1/16,\quad d_0=1/32,\quad
 \lambda=(32\,4^{k_R} k_R u)^{-1},\quad
 D=\ceil{40/(\lambda a_0)}.
\]
A supported Hamiltonian commutator in normalized Hilbert space is skew-adjoint, vanishes on the local identity block, and has absolute row and column sums at most \(2^{k_R+1}\|H_X\|\) in physical units. This follows by Cauchy--Schwarz from local dimension \(4^{k_R}\) and commutator operator norm \(2\|H_X\|\). Under \(e^{xW}\) conjugation its Hermitian part has matrix entries multiplied by \(\sinh(x(w_i-w_j))\), where \(|w_i-w_j|\le k_R\). It is supported on the nonidentity-on-\(X\) subspace \(P_X\). For \(0\le x\le\lambda\), summing the resulting upper quadratic forms over \(X\) costs at most \(W/16\), using \(\sum_X \|H_X\|P_X\le JW\) and the definition of \(\lambda\). The complex bias form is bounded by
\[
 |\xi_{j(i)}|e^x\|(1-\Pi_i)\psi\|_2\|\Pi_i\psi\|_2
 \le \tfrac14\|(1-\Pi_i)\psi\|_2^2+e^{2\lambda}|\xi_{j(i)}|^2\|\psi\|_2^2 .
\]
During a ramp of \(x\) from zero to \(\lambda\) over \(4\lambda\) time, its derivative costs \(W/4\). The cold Hermitian form is at most \(-W\). It pays these terms, leaving norm growth at most \(\exp(e^{2\lambda}s'\sum_i|\xi_{j(i)}|^2)\) on an interval of length \(s'\), including on a ramp whose endpoint is weighted by \(e^{\lambda W}\). The same unweighted estimate holds on the remaining intervals and with masks.

For a nonempty tile set \(C\), put \(m=|C|\). Define \(f=\mathbf1_{[-3/2,3/2]}*\mathbf1_{[-1/2,1/2]}\) on the real line. It equals one on \([-1,1]\), vanishes outside \([-2,2]\), and is between zero and one. The Fourier transform is bounded by \(\min(3,4/\theta^2)\). Its inverse Fourier measure has total variation less than three, by integration of that bound. Let
\[
  L=f(W/(a_0m)),\qquad Q_>=I-L .
\]
The high filter \(Q_>\) times \(e^{-\lambda W}\) has norm at most \(e^{-\lambda a_0m}\), and \(Q_>\) is an integral of tensor products of onsite phases \(e^{i\theta (1-\Pi_i)/(a_0m)}\) with total absolute mass at most four. These phases fix the vacuum. Use \(D\) consecutive checkpoints at \(4\lambda\) intervals, which fit within \(2561\) time units. Write \(F_z\) for the unfiltered map at mask \(z\), and \(\widehat F_z\) for its all-high version. On the tile polydisc of radius \(\rho=(2S_0 w^2)^{-1/2}\) a full slab has
\[
 \|F_z\|_{2\to2}\le e^{2m},\qquad
 \|\widehat F_z\|_{2\to2}\le e^{2m-D\lambda a_0m}.
\]
Indeed \(s'\le2S_0\), the active domain has at most \(mw^2\) sites and the ramp penalty applies at each checkpoint. The maps are entire by their finite-dimensional time-ordered series.

For \(A\subset C\) mark the support of an analytic term by
\[
 T_A F_z=\sum_{J\subset A}(-1)^{|A|-|J|} F_z(\xi\,{\bf1}_J).
\]
Summing over \(A\) recovers the actual biased map. Terms for masks not enabling \(A\) vanish. Cauchy's coefficient bound on radius \(\rho\) shows that a map of norm at most \(M\) on the polydisc has \(\|T_AF_z\|\le M\theta^{|A|}\), where \(p_b=|\xi|/\rho=2|b|/\rho\) and \(\theta=p_b/(1-p_b)\le2p_b\). In exact-replacement units use \(p_b=|b|/\rho\). For \(|A|\ge d_0m\) apply this to \(F_z\) before the word expansion. The sum over all masks and these marked sets is at most \([4e^2\theta^{d_0}]^m\le(t_\circ/4)^m\) for \(p_b\le p_\circ\). For \(|A|<d_0m\) the all-high contributions sum to at most \([2e^{2-D\lambda a_0}(1+\theta)]^m\le(t_\circ/8)^m\). It remains to bound the difference \(F_z-\widehat F_z\) on the sparse marked sets.

\subsection{One Pauli word and many spatial buffers}

Telescope the difference of the two ordered products. In each term the first low checkpoint is \(L\), all earlier checkpoints carry \(Q_>\), and all later ones are unfiltered. Expand this one \(L\) into its diagonal Pauli rank-one projectors. A surviving word has weight less than \(2a_0m\). On at most \(mw^2\) sites the number of such words is bounded by \([18(w+1)^2]^m\). For example, for \(N\ge m\) one can bound the sum through weight \(m\) by weighting with \((m/(3N))^j\) under \((1+3m/(3N))^N\). For \(N<m\) use \(4^N\). The other filters are the phase integrals above. Over all choices of root checkpoint their total mass is at most \(\sum_{j=1}^D4^{j-1}<4^D\).

Here is the locality input. McDonough, Yin, Lucas and Zhang \cite[Theorem 4.4, Corollary 4.9 and Section 4.4]{MYLZ} bound \(2^{-q}\) times the norm of the \(q\)-fold nested commutator of an evolved norm-one root with norm-one probes inside mutually separated buffers by the product, over buffers, of sums of irreducible entry-to-probe paths. The root must be supported outside all those buffers and the interactions have a local factor graph. A path of \(j\) interactions contributes \((2s)^j/j!\) times the product of the interaction norms. Their ordered-integral extension for time-dependent interactions bounds this factor by using the supremum of the norms on each fixed footprint. In the present square geometry a buffer expanded from a tile by \(\floor{w/4}\) in each coordinate has entry-to-probe length at least \(\ell=\floor{w/(16(R+1))}\). We can use
\[
 V_R=(4R+5)^2,\quad M_R=2^{V_R},\quad
 \Delta'=4V_RM_R^2,\quad C_R=10^4(V_R M_R)^4 .
\]
These overcount the possible local footprints, a continuation choice in their overlap graph and the two boundary cardinalities divided by \((w+1)^4\), respectively. They can be obtained by listing every subset of the fixed neighbourhood of a site and using at most \((3w+2R+2)^2\) boundary-region sites. Group terms with identical footprints. With Liouville Hamiltonian norm at most \(2u\) per term, and elapsed slab time at most \(2S\), the path bound and its factorial tail give a factor per selected buffered probe of at most
\begin{equation}
 \mathcal E(w,u,S)=2C_R(w+1)^4
                  \left(\frac{24u\Delta'S}{\ell}\right)^\ell .
 \label{eq:path}
\end{equation}
For example \(\sum_{j\ge\ell}x^j/j!\le (ex/\ell)^\ell\) for \(x\le\ell\), by exponential tilting. Here \(x\le8u\Delta'S\), and \(8e<24\). All width choices below ensure this sufficient restriction.

Use common onsite clocks across masks. On each side of the selected root, enlarge a physical site's Liouville factor by all auxiliary modes used there in \eqref{eq:dilation}. Each mode is used only once, so the output vacuum contractions can be deferred until the end of that side. Insert masked vacuum projections as averages of onsite Pauli conjugations, and place a static binary flag at every microscopic site to control the retained Hamiltonian terms and the onsite mask choices. The trajectory unitary, with the filter phases, fixes the tensor Liouville vacuum in every flag sector. For a root word \(P\), the initial vector of the forward side with selected centered auxiliary factors is supported on the Pauli support and marked tiles, with vacuum elsewhere. If this vector is \(v_B\otimes\Omega_{B^c}\), its propagation is achieved by evolving the local creator \(|v_B)(\Omega_B|\) as an operator and applying it to the vacuum. The creator's norm is \(\|v_B\|_2\). For the backward adjoint vector start from \(P\) and vacuum instead, and take the weighted contractions at the output. Their Hilbert norms are the same auxiliary factors as in the forward case. Thus both sides reduce to ordinary operator locality in a tensor product. The trajectory may be reversed for the adjoint. The local dimension can increase with the number of arrivals, but the cited operator-norm bound is independent of it.

The flip of all flags in one target tile converts a mask difference into a commutator, followed by a unitary and a diagonal-sector compression. More explicitly, for a flag-diagonal \(M\) and flip \(X_j\), the \(z\) block of \(X_j[X_j,M]\) is \(M_z-M_{z\oplus j}\). The different flips commute. In the interaction frame of all the onsite kicks the probes stay in their target tiles, and the conjugated time-dependent Liouville Hamiltonians maintain their supports and norm bound. The masks and trajectories here do not move interactions to long range. The root is disjoint from the buffers that avoid its Pauli support and marked tiles. A site can meet at most four of the extended buffers, and a whole marked tile can meet at most nine. Thus at most \((8a_0+9d_0)m=25m/32\) buffers are spoiled. Choose from the remaining tiles one of the four classes modulo two in both coordinates. At least \(d_0m\) buffers remain with a gap exceeding \(R\). This gives the separated buffers required for \eqref{eq:path}, for all fixed masks on the other bits. A possibly fractional lower bound \(d_0m\) is interpreted using the available integer number of buffers.

Finally, for a marked tile the centered tensor of all its Hilbert auxiliary inputs differs from their vacuum by squared norm \((1+b^2)^N-1\), for \(N\) formal events. On one side of a deterministic root the mean count is at most \(4S_0w^2\), since the formal rate is two in these units. Jensen's inequality and the Poisson generating function bound its expected norm by
\[
 \varrho=\sqrt{e^{p_b^2}-1}\le2p_b .
\]
Split each centered tile across the root into a centered factor before, one after, or their product. Distinct tiles and disjoint time intervals have independent counts. Therefore each marked tile costs at most \(2\varrho+\varrho^2\) after taking norms. This uses independence of the norm upper bounds, even though the trajectory maps depend on all the times. A Pauli projector splits the trajectory into an outer product of the two vectors. The discrete product rule assigns each chosen mask difference to one of the vectors, fixing the bit in the other at one endpoint. With \(r'\) probe bits this produces at most \(2^{r'}\) terms, each paying \(\mathcal E^{r'}\) from \eqref{eq:path}. The other bits cost at most \(2^{m-r'}\). These statements also follow by applying \(\nabla(fg)=(\nabla f)g(1)+f(0)\nabla g\) repeatedly. The total sparse low part is at most
\begin{equation}
 4^D\left[36(w+1)^2\,\mathcal E(w,u,S_0)^{d_0}(1+\varrho)^2\right]^m .
 \label{eq:low-bound}
\end{equation}
All estimates are taken before averaging and the integrable Poisson norm bounds justify the averages.

\subsection{Width and the short first slab}

Let \(K_R=20480\,4^{k_R}k_R+1\), so \(D\le K_Ru\). Select \(A_R\) as the first power of two satisfying
\begin{align}
 A_R&\ge128(R+1),&
 A_R&\ge3072(R+1)\Delta'S_0,\nonumber\\[-2pt]
 \frac{A_R}{512(R+1)}
 &\ge 38+2K_R+\tfrac{17}{8}(3+\log_2 A_R)
         +\tfrac1{32}\ceil{\log_2(2C_R)} .
 \label{eq:width-search}
\end{align}
The tests terminate. For the least power of two \(w\ge A_Ru\), they give \(\ell\ge w/(32(R+1))\), \(24u\Delta'S_0/\ell\le1/4\) and \(\log_2(w+1)\le(3+\log_2 A_R)u\). Hence
\[
 \log_2\!\left(4^D36(w+1)^2\mathcal E^{d_0}\right)
 \le2D+6+(2+4d_0)\log_2(w+1)+d_0\log_2(2C_R)-2d_0\ell
 \le-32u .
\]
Using \((1+\varrho)^2<2\), \(m\ge1\) and the choice of \(p_\circ\), \eqref{eq:low-bound} is at most \((t_\circ/8)^m\). Together with the dense and all-high estimates this proves \(\|K_C\|_{2\to2}\le(t_\circ/2)^m\). The source product on a full slab has norm at most \(2^m\) by its per-site normalized factor \(\sqrt{1+b^2}\). The same is true with Pauli factors on injected sites.

For a bath start in a single slab of length \(0\le s<S_0\), use the same complex variables in the generator and the initial relative factors \(I+\xi_j Z/2\). Their product grows in norm by at most \(e^{m/(16S_0)}\) on the same polydisc, or \(e^{m/(4S_0)}\) for \(I+\xi_j Z\) in exact-replacement units. The short propagator costs at most \(e^{e^{2\lambda}m/2}\). Both total bounds fit within \(e^{2m}\). Thus the dense estimate is unchanged. In the sparse part use no filters. The marked tensor on one tile now contains its initial data factors and all its auxiliary inputs. Its centered squared norm is \((1+b^2)^{N_j+K_j}-1\), with \(N_j\le w^2\) and \(\bE K_j\le2S_0w^2\). Its expected norm is at most \(\sqrt{e^{p_b^2}-1}\). With no Pauli root, only buffers meeting marked tiles need be discarded. The creator-and-probe argument pays at least \(d_0m\) factors of \eqref{eq:path}, with neither word nor Fourier count. In exact-replacement units the analogous mean plus initial site count is at most \((S_0+1)w^2\le2S_0w^2\). Both cases are bounded by \( [2\,\mathcal E^{d_0}(1+\varrho)]^m\) for the sparse contributions, which is at most \((t_\circ/8)^m\) by \eqref{eq:width-search}. This proves \(\|K_C v_{\rm bath}\|_2\le t_\circ^m\) for the short slab as needed.

\section{The initial boundary for arbitrary product states}
\label{app:source}

The source estimate for a short slab genuinely uses a weak product. Even at \(b=0,H=0\), a pure all-up product on \(N=w^2\) sites gives
\[
 \|K_{\{j\}}v\|_2^2=(1+e^{-2s})^{N}-1
\]
in longitudinal units \(s=\gamma T\). Thus the one-tile linear-width estimate cannot hold at fixed exposure for all input products. For the first full slab we use a longer smoothing time and a \(1\)-to-\(2\) insertion bound.

\subsection{Trace norm on a complex-bias disk}

Here temporarily take units \(\gamma\) and write \(\mathcal D_\zeta=\mathcal L_\zeta/\gamma\). For complex \(|\zeta|\le1/4\), retain the original linear generator with transition coefficients \(r_\pm=(1\pm\zeta)/2\). Add a flag qubit. For each transition \(L_\pm\in\{\sigma_-,\sigma_+\}\), choose a physical flag-diagonal jump
\[
 L_\pm\otimes\operatorname{diag}(a_\pm^0,a_\pm^1),\qquad
 |a_\pm^0|=|a_\pm^1|=\sqrt{|r_\pm|},\quad a_\pm^0\overline{a_\pm^1}=r_\pm .
\]
On flag sectors \(0,1\) use opposite diagonal Hamiltonians \(+\frac12\sum_\pm\Im(r_\pm)L_\pm^\dagger L_\pm\) and its negative. Dephasing acts with identity on the flag. The \(01\) block evolves under \(\mathcal D_\zeta-\mathcal R_\zeta\), where
\[
 \mathcal R_\zeta(X)=\frac12\sum_\pm (|r_\pm|-\Re r_\pm)
                  \{L_\pm^\dagger L_\pm,X\}.
\]
Indeed the jump gain in that block has coefficient \(r_\pm\), the physical anti-commutator has coefficient \(|r_\pm|\), and the opposite flag Hamiltonians reproduce the imaginary anti-commutator. The sum of the absolute coefficients of the residual left and right multiplications is at most \(|\zeta|^2\), since \(\Re r_\pm\ge3/8\) and \(|r_\pm|-\Re r_\pm=(\Im r_\pm)^2/(|r_\pm|+\Re r_\pm)\).

The off-diagonal restriction of the physical channel is completely trace-norm contractive, by embedding \(X\) as \(X\otimes|0\rangle\langle1|\) and compressing the same output block. Duhamel in the residual gives \(1\)-norm bound \(\exp(s|\zeta|^2)\) including an auxiliary reference. The Hilbert real form in the \(I,Z\) block and the nonpositive transverse forms give \(2\)-norm bound at most this same quantity. Tensoring the Hilbert bounds, or the complete trace bounds, and interpolating proves \(p\)-norm growth at most \(\exp(s\sum_i|\zeta_i|^2)\) for \(1\le p\le2\). The holomorphic object used by Cauchy's formula is the original generator. The flag representation is just a norm estimate at each disk point. In the units \(\gamma/2\) of Appendix~\ref{app:slabs} take \(\zeta=\xi/2\) and multiply rates by two. The bound \(\exp(s\sum_i|\xi_i|^2)\) is still sufficient in these units, including for the following forward or backward propagation separately.

\subsection{Smoothing and separation at the source}

We state precisely the required hypercontractive input. King's Theorem 1 and Eq.~(13) \cite{King} hold for a tensor product of unital one-qubit completely positive semigroups with positive self-adjoint generators, each rescaled to least traceless eigenvalue one. In normalized Schatten norms their \(p\)-to-\(q\) norm is one when \(1<p\le q\) and the largest \(\exp(-s_i)\) satisfies \(\exp(-s_i)\le\sqrt{(p-1)/(q-1)}\), with \(s_i\) the time in the rescaled generator. Here the cold generator is diagonal in Pauli coordinates, a completely positive unital Pauli semigroup, and its least traceless decay in the \(\gamma/2\) units is at least one. Split the complex generator as the Hamiltonian plus half the cold bath and half the bath with twice the complex polarization. Interleaving the two by the product formula allows increasing \(p-1\) at rate at least one over a smoothing interval, while Hamiltonian unitaries are isometric in all these norms and the warm half pays its complex \(p\)-norm bound. The estimate then holds for the simultaneous dynamics by convergence of the ordered product formula. It is uniform over each mask and over any bounded time dependence.

Let \(Q=\ceil{\log_2(2u)}\). Choose a range-dependent power of two \(A'_R\) below. Put
\begin{equation}
 w=\text{least power of two at least } A'_R uQ,\qquad
 S_1=5124+4\ceil{\log_2(2w)},\qquad
 \rho_1=(16S_1w^2)^{-1/2}.
 \label{eq:long_slab}
\end{equation}
Use slabs of duration in \([S_1,2S_1]\) in units \(\gamma/2\), which is possible whenever \(\gamma T\ge2S_1\). Take \(2|b|\le p_\circ\rho_1\). On \(mw^2\) sites the \(1\)-to-\(p\) embedding of normalized Schatten norms for \(p=1+(2w)^{-2}\) costs at most \(2^{m/4}\). Run the smoothing for \(4\ceil{\log_2(2w)}\) units at the beginning of the slab. It reaches \(p=2\) according to King's bound. Use the high-weight ramps after this initial interval, with the same \(\lambda,D,a_0\) as before, but now take the sharp low projector onto \(W<a_0m\) and its complement. These ramps fit in \(S_1\). The complex growth in the \(p\)-norm and the later Hilbert ramps is bounded by \(\exp(4s\sum_i|\xi_i|^2)\le e^{m/2}\) on the polydisc, with \(s\le2S_1\). Thus the \(1\)-to-\(2\) norms of the whole and all-high maps obey the former \(e^{2m}\) and \(e^{2m-D\lambda a_0m}\) bounds. The dense and all-high sparse sums of Appendix~\ref{app:slabs} then apply unchanged with \(p_b=2|b|/\rho_1\).

For the sparse low part expand the all-high product using \(Q_>=I-L\) at each of the \(D\) checkpoints, where \(L\) is now sharp. Subtract from the whole product. The all-identity term cancels, leaving at most \(2^D\) signed nonempty subsets of low projectors, with no high filters remaining. Expand every selected low projector in its Pauli words and split at one selected word. There are at most \(2^D[18(w+1)^2]^{Dm}\) terms. The projector representation used on both sides is
\begin{equation}
 |P)(P|=4^{-N}\sum_{G\in\{I,X,Y,Z\}^{\otimes N}}
                  \chi_P(G)\ad_G,\qquad GPG^\dagger=\chi_P(G)P ,
 \label{eq:Pauli-twirl}
\end{equation}
where character orthogonality gives the identity and total absolute mass one. In particular it controls ordinary operator norm as well as Hilbert norm. A smooth Pauli weight phase alone would not give that operator-norm conclusion.

At a fixed root the rank-one split has \(1\)-to-\(2\) norm bounded by the Hilbert norm of its forward vector times the ordinary operator norm of its backward observable. Keep complex bias only on the marked tiles \(A\), evaluate the map on their polydisc, and apply a mixed mask difference on separated unmarked buffers. The forward vector is controlled by the vacuum-preserving Hilbert dilation \eqref{eq:dilation}, valid at these complex biases, and by the creator argument. Poisson averaging of the Hilbert norm of all inserted affine kets costs at most \(\exp(s_f\sum_i|\xi_i|^2)\) for forward duration \(s_f\). Only the root and marked tiles contribute to its initial creator support.

For the backward observable use the adjoint of the physical flag block above, plus its residual. The off-diagonal sector is fixed and the adjoint uses conjugate coefficients. The norm-one root observable is tensored with the appropriate off-diagonal flag matrix unit at each marked site. Other flag factors start at identity, so the extra support is restricted to the marked sites. The physical on-site adjoints in a product formula are compressions of unitary conjugations on larger on-site factors. Each auxiliary factor is used only once, so these contractions can be deferred to the end. They contract operator norm. Expand the residual in ordered left or right multiplications at marked sites. Each normalized multiplication \(X\mapsto BXC^\dagger\) with \(\|B\|,\|C\|\le1\) similarly has a unitary compression using dilations of \(B,C\) in two separate on-site flag sectors and an off-diagonal matrix unit. Creating the extra units increases the root support only inside marked tiles. The total absolute residual cost for backward duration \(s_b\) is at most \(\exp(s_b\sum_i|\xi_i|^2)\), by the bound on the sum of its coefficients and the ordered integral factorials. All intermediate projectors are represented by \eqref{eq:Pauli-twirl}.

In both evolutions the extra on-site operations preserve the range and intersite norm in an on-site interaction frame. The mask flags use different factors from the complex-bath flags. The same separated buffers avoid the support of the root and the marked tiles. The locality estimate \eqref{eq:path} and the discrete product rule across the rank-one split apply to those buffers. The product of complex norm costs is at most \(e^{|A|/8}\) since \(s_f+s_b\le2S_1\). One applies Cauchy's estimate to the original analytic map after combining forward and backward, which are paired with their correct adjoints. The exact time-dependent trajectories are recovered as the limit of the finite product formulas. The locality estimates hold uniformly in their dilation dimensions and time partitions. Summing the marked sets with their Cauchy factors and the remaining mask signs gives the sufficient sparse bound
\begin{equation}
 \left[2^D\,4\,[18(w+1)^2]^D\mathcal E(w,u,S_1)^{d_0}\right]^m .
 \label{eq:sparse_long}
\end{equation}
Indeed the size and filter bracket bounds the word and checkpoint choices, \(2^m\) accounts for mask differences and their unselected bits, and \(\sum_A(e^{1/8}\theta)^{|A|}\le2^m\). The same estimates hold for root products that include mask vacuum projections at the ends.

It suffices to select \(A'_R\) as the first power of two passing the following tests, with \(B_R=5144+4\log_2 A'_R\):
\begin{align*}
 A'_R&\ge128(R+1),\qquad A'_R\ge3072(R+1)\Delta' B_R,\\
 \frac{d_0A'_R}{16(R+1)}
 &\ge 34+K_R(14+2\log_2 A'_R)
     +d_0\ceil{\log_2(2C_R)}+4d_0(4+\log_2 A'_R).
\end{align*}
The search terminates. To verify the bound, \(S_1\le B_R Q\), \(\ell\ge w/(32(R+1))\), and \(24u\Delta'S_1/\ell\le1/4\). Also \(\log_2(w+1)\le(4+\log_2 A'_R)Q\), \(D\le K_Ru\), and \(\log_2\mathcal E\le\log_2(2C_R)+4\log_2(w+1)-2\ell\). Substituting gives a bracket in \eqref{eq:sparse_long} at most \(2^{-32uQ}\). Combining the three estimates gives
\[
 \|K_C\|_{1\to2}\le t_\circ^{|C|}\qquad
 \text{if } \ \  |b|\le \frac{p_\circ}{16A'_R\sqrt{B_R}\,u Q^{3/2}} .
\]
The chosen polarization implies \(2|b|\le p_\circ\rho_1\) by \(w<2A'_R uQ\). At the first boundary each disjoint spatial component acts on a product of unit normalized \(1\)-norm. At later boundaries, the bound also implies the needed \(2\)-to-\(2\) estimate by \(\|X\|_1\le\|X\|_2\). The open component bound follows with \(t=2t_\circ\), using the same gluing, conditional screening and separator. This proves \eqref{eq:arbitrary-main} with \(s_1=2S_1\).

\subsection{A size-dependent onset in the full linear window}

In physical exposure \(s=\gamma t\), split the real bath into half the cold bath and half the bath with polarization \(2b\). The latter is physical for \(|b|\le1/2\). Its \(1\)-to-\(1\) norm is one. In one-site Hilbert space the \(I,Z\) Hermitian part of the doubled-polarization bath has largest eigenvalue \((\sqrt{1+4b^2}-1)/2\le b^2\). Thus the product residual half-bath has \(2\)-to-\(2\) growth at most \(\exp(\Delta Nb^2/2)\) on \(N\) sites. Interpolating for \(p\in[1,2]\) gives its exponent \(\Delta Nb^2(1-1/p)\). The cold half has least traceless decay at least \(1/4\) in these units. Along \(p(v)=1+e^{-(s-v)/2}\), use King's smoothing and interleave the unitary Hamiltonian as before. Since \(\int_0^s(1-1/p(v))\dd v\le2\), for any initial relative state of unit normalized trace,
\begin{equation}
 \log\|2^N\rho(s)\|_2\le 2Nb^2+N(\log 2)e^{-s/2}.
 \label{eq:global_renyi}
\end{equation}
For a bath launch, \(\log\|2^N\rho(s)\|_2\le(5/2)Nb^2\) for every \(s\): use the same smoothing argument with initial \(p(0)\)-norm at most its \(2\)-norm \(e^{Nb^2/2}\). For fixed small arrays this also yields a tracial-readout test. The relative entropy of any measured bath-start law against its tracial product detector law is at most \(5Nb^2\), by scalar Jensen for the order-two entropy and data processing. Pinsker then bounds their TV difference by \(|b|\sqrt{5N/2}\).

To use \eqref{eq:global_renyi} on an arbitrary correlated system launch, leave initial and final component legs open. A fixed component \(G\) has relative Hilbert map \(A_G\) of \(2\)-to-\(2\) norm at most \(t^{|G|}\). Summing its complement yields a physical trace-preserving map on disjoint complementary wires, including their unused traces. Applying \(A_G\) first and then the complementary map therefore costs at most
\[
 \|(A_G\otimes\Psi_G)v\|_1
 \le\|(A_G\otimes I)v\|_1
 \le t^{|G|}\|v\|_2 .
\]
Unequal relative density dimensions are taken with the trace factors of the corresponding input and output spaces. The first inequality is ordinary trace-contractivity in those conventions. After a burn-in of \(2\log(n+1)\), \eqref{eq:global_renyi} gives \(\|v\|_2\le2e^{2nb^2}\). Delete the first layer of the remaining \(M\) full linear slabs. As in Lemma~\ref{lem:deletion} its cost is at most \(n\|v\|_2(100t)^M/(1-100t)\). Choose \(M=O(nb^2+\log(2+n/\epsilon))\), place the retained slabs at the end of the binary horizon, and sample from the tracial product on the new initial boundary. This is the size-dependent assertion in Theorem~\ref{thm:product}. For complete loss with a reference from an arbitrary distributed input, the simpler Pauli expansion in Section~\ref{sec:memory}, with \(q=n\), instead yields an \(O_R(n+\log(n/\epsilon))\) exposure. Neither argument supplies the full linear-scale, size-independent arbitrary-product onset.

\section{The noisy refrigerator and its resource lower bounds}
\label{app:refrigerator}

\subsection{Reversible score compression}

Fix \(a=3\) and a small \(u_0>0\). For \(0<b\le u_0/3\), take \(k\) largest with \(b3^k\le u_0\), and put \(u_j=b3^j\). A level-\(j\) square consists of nine disjoint level-\((j-1)\) squares. Their preparations run in parallel without interactions across their boundaries. At level zero the single spin is retained and its score is \(F_0=Z\) on its basis labels. Above zero choose the number of retained binary digits
\[
 q_j=\min\{9q_{j-1},\,Q_0+\ceil{8\log_2(2+\min(j,k-j))}\},\qquad q_0=1 ,
\]
where the fixed integer \(Q_0\ge1\) will be chosen using a variance bound. Given the retained labels \(y_1,\ldots,y_9\) of the children, form the number \(X_j=3^{-1}\sum_i F_{j-1}(y_i)\). Sort their \(2^{9q_{j-1}}\) joint words by this score and split the sorted list into \(2^{q_j}\) bins of equal size. The permutation that writes the bin and its within-bin rank uses precisely the same bits. Retain only the bin label for the next stage, leaving all other spins in the array but outside later active supports. Define \(F_j\) to be the uniform conditional mean of \(X_j\) in the bin. No measurement of \(X_j\) or blank workspace is required.

Use descending order with complement-symmetric ties, assigning paired zero-score strings to opposite ends of a tie. Under a uniform input each bin is equally likely. The scores are centered and \(1\)-sub-Gaussian: the bound \(\bE e^{tF}\le e^{t^2/2}\) holds at level zero, is preserved by the normalized sum of nine independent scores, and is preserved by conditional expectation. Complementing all bits reverses the score, and the first retained bit has the sign convention giving \(Z\) correlated with \(F_j\) by \(\bE|F_j|\).

For \(M\) equal-rank bins and a scalar score with this sub-Gaussian bound, clipping at \(\pm D_M\), \(D_M=2\sqrt{\log(2M)}\), costs mean-square error at most \(4e^{-D_M^2/2}\), by integrating the tail. On the clipped line the sum of bin ranges is at most \(2D_M\). The sum of squared ranges is at most the square of this sum, and within-bin variance is bounded by one quarter of the squared range. Since bins are equiprobable, the mean-square loss to the conditional expectation of the original score is at most \(C(1+\log M)/M\), by the triangle inequality with clipping. A singleton bin incurs zero loss. Orthogonal projection gives
\[
 \bE F_j^2=\bE F_{j-1}^2-\bE|X_j-F_j|^2 .
\]
Each integer value of \(\min(j,k-j)\) occurs at most twice. At noncapped stages \(M\ge2^{Q_0}(2+\min(j,k-j))^8\). The series of loss bounds is summable and can be made at most \(1/4\) by a fixed effective choice of \(Q_0\). Then \(\bE F_k^2\ge3/4\). The sub-Gaussian tail also gives \(\bE|F_k|^4\le16\), so interpolation yields \(\bE|F_k|\ge c_*=(3/4)^{3/2}/4>0\).

\subsection{Physical routing, guard cost and weak-signal stability}

At stage \(j\), move the \(9q_{j-1}\) retained child factors to a compact nearest-neighbour path in the square of side \(3^j\). Any desired repositioning extends to a permutation of the full square, realizable in at most \(3\cdot 3^j\) parallel SWAP layers. To see this, draw each token as an edge from its source row to its destination row. The regular bipartite multigraph of degree \(3^j\) decomposes into perfect matchings by Hall's condition and iteration. The matching colors give intermediate columns. Sort by that column in each row, by destination row in each column, and finally by destination column within each row, using odd-even adjacent swaps for at most \(3^j\) steps each. The chosen path fits in the square because \(q_{j-1}\le9^{j-1}\).

An arbitrary basis permutation on \(m\) adjacent spins has a reversible nearest-neighbour circuit with no initialized workspace and at most \(\poly(m)4^m\) elementary gates. Decompose it into at most \(2^m\) swaps of basis words, route each along a Gray path using \(O(m)\) single-bit-difference swaps, and undo the intermediate changes. A swap of two basis words differing at one bit is an \(X\) gate conditioned on the other bits. Its exponent can use the product of the controlling \(Z\)-projectors times \((I-X)/2\) on the target. After a target Hadamard this expands into at most \(2^m\) commuting \(Z\)-string phases. Compute each parity onto an involved spin with CNOT gates, rotate, and uncompute, with nearest-neighbour SWAP routing as needed. No guessed measurement branch is used. The score tables are rational, obtained by sorting and adding a list of polynomial length in \(j\), since \(q_{j-1}=O(1+\log(j+1))\). Their bit lengths are polynomial in \(k\). The local permutation depth \(d_j\) is bounded by \(C(j+1)^A\) for fixed effective \(C,A\). With a bounded incident-strength elementary slot of length a fixed multiple of \(\pi/J\), the whole level-\(j\) block takes
\[
 T_j\le (C'/J)\sum_{s=1}^j (3\cdot3^s+d_s)\le C_T\,3^j/J .
\]
The last constant can be computed by bounding the eventual ratio of the polynomial and the exponential. Serializing within the path and using disjoint exchanges across squares respects the incident bound, with a constant factor available for amplitude slack.

During the parent stage after its children finish, protect in the analysis the retained tokens, their current SWAP partners, and all spins in the compact permutation while it runs. This deterministic space-time guard has volume at most a constant times \(q_{j-1}(3^j+d_j)/J\). In the representation \eqref{eq:dilation} the rate of formal and dephasing events together is at most \((1+\alpha)\gamma=\vartheta\gamma\). Thus the probability \(p_j\) of a guard event satisfies
\begin{equation}
 p_j\le C\,\vartheta r\,q_{j-1}(3^j+d_j),\qquad
 \sum_{j=1}^k p_j\le C_P\,\vartheta r\,3^k .
 \label{eq:guard-fridge}
\end{equation}
For the second inequality \(q_{j-1}=O(1+\log(k-j+3))\) at the large scales, and the corresponding sum against \(3^{j-k}\) is finite. With no guard event, the retained marginal evolves by the exact desired permutations and normalized partial trace, regardless of what happened to ignored registers. During a guarded SWAP both endpoints evolve unitarily, and after the gate one tracks the moved tensor factor. Outside the guard every formal event preserves trace on the ignored factor. Thus the clean marginal calculation holds also for the formal endpoint trajectories. Guard clocks occur after the nine child preparations and are independent of their past. Neither these flags nor the comparison that suppresses noise on the guard is a physical operation.

We need a bound on the magnitude of the \emph{bad} conditional marginal as a deviation from the tracial state. For an \(m_j=9^j\) site child square with \(N\) formal jumps, use the relative source \(\bigotimes (I+bZ)\), together with all the auxiliary kets of \eqref{eq:dilation}. The enlarged unitary fixes the full Hilbert vacuum and contracts upon taking output vacuum bras and partial trace. The conditional branch's squared deviation from the relative identity is bounded before averaging by
\[
 (1+b^2)^{m_j+N}-1.
\]
Indeed the overlap of the input with the full vacuum is one and each added warm factor has squared norm \(1+b^2\). The dephasing kicks have no biased auxiliary. Let \(A=1+b^2\), and let \(\mu,\mu_Z\) be the independent means of the formal and dephasing event counts in a guard. Conditional on a nonempty guard, the correction to the formal count's exponential moment is
\[
 \bE(A^{N_G}\mid N_G+Z_G\ge1)
 = e^{\mu b^2}\frac{1-e^{-(A\mu+\mu_Z)}}{1-e^{-(\mu+\mu_Z)}}\le A e^{\mu b^2}.
\]
The inequality uses concavity of \(1-e^{-x}\) and \(A\ge1\). For an empty guard the count there is zero. Outside counts are independent. Conditional Hilbert deviations, both on success and failure and also unconditionally, are bounded by \(C_1u_j\): the squared-norm estimate after Jensen is at most \(A^{m_j+1}\exp(m_j\gamma T_j b^2)-1=O(u_j^2)\) when \(\vartheta r\,3^k\) is bounded. This holds for the physical average, and it uses no positivity of the individual formal branches. The same norm bound holds for the noiseless state.

If \(A_1,A_2\) are relative trace-one matrices with Hilbert deviations at most \(v\le1\), expansion on the distinct supports of their traceless factors gives
\begin{equation}
 \|A_1^{\otimes9}-A_2^{\otimes9}\|_2
 \le\!\left(\sum_{s=1}^{9}\binom9s s^2v^{2s-2}\right)^{1/2}\!
          \|A_1-A_2\|_2
 \le 3(1+C_2v^2)\|A_1-A_2\|_2 .
 \label{eq:product-lip}
\end{equation}
Different supports in the tensor expansion are orthogonal. Within a support of size \(s\), telescope the \(s\) factors to get \(s v^{s-1}\) times the one-copy difference. If \(R_j,R_j^{(0)}\) are the actual and noiseless retained densities, the error made in just the parent stage is at most \(2C_1p_j u_j\) relative to the ideal parent map on the actual children's product. This follows by writing the mixture over the parent guard and using both conditional norm bounds. That parent map contracts \(2\)-norm, and different child squares are independent until it runs. Use \eqref{eq:product-lip} and divide at each stage by \(u_j=3u_{j-1}\). Taking \(u_0\) sufficiently small gives \(\prod_j(1+C_2C_1^2u_j^2)\le \exp(O(\sum_j u_j^2))=O(1)\). With zero initial error this proves
\[
 \|R_k-R_k^{(0)}\|_2\le C_3 u_k \vartheta r\,3^k .
\]

The input expansion \(\bigotimes(I+bZ_i)\) has constant and linear terms followed by a remainder of norm \(\big((1+b^2)^{9^k}-1-9^k b^2\big)^{1/2}\le C_4u_k^2\). In the ideal permutation, the conditional mean of the input sum given the retained label is \(3^kF_k\). Induct on the levels using child independence under the uniform law, then apply the conditional mean on the parent bin. Therefore \(\|R_k^{(0)}-I-u_k F_k\|_2\le C_4u_k^2\). The \(Z\)-mean of the designated first bit is at least \(u_k(c_*-C_4u_k-C_3\vartheta r\,3^k)\). One may choose a rational \(u_0\) with \(C_4u_0\le c_*/4\), and \(\vartheta r/b\) small enough that \(C_3u_0\vartheta r/b\le c_*/4\). The output then has fixed bias at least \(c_*u_0/6\), since \(u_k>u_0/3\).

To reach a chosen fixed blank error \(e\), combine a fixed number of these independent outputs in a larger square, using a reversible odd-input majority permutation after routing. For the noiseless comparing gate, a product measurement of \(Z\)'s has all biases at least \(c_*u_0/6\), so the majority error is at most \(e/2\) for a fixed sufficient odd number (use the usual bounded-variable exponential inequality). Coherence on each input does not affect this population because the majority acts by a basis permutation. Slots without guard noise implement the same reduced permutation, even if their partner registers are mixed. Suppressing the dissipator on the live factors and endpoints just during this extra stage costs at most \(C_e'\vartheta r\,3^k\) in half diamond norm by the gate Duhamel estimate. Choose the ratio bound smaller so this term is at most \(e/2\). Every constant so chosen depends on finite counts, or on the displayed convergent series with elementary tails. They give admissible \(c_e,C_e,b_0\) in Proposition~\ref{prop:fridge}. At \(\alpha=1\) the same proof can use physical replacement clocks. No simulation step in the construction ignores the actual noise on the factory during a wait.

\subsection{Entropy and locality lower bounds}

The resource converse follows from an entropy budget that does not require a finite-rate reset representation. For a finite isolated region \(V\) with an inert reference \(E\) write
\[
 D_V=D(\rho_{VE}\Vert I/2^{|V|}\otimes\rho_E).
\]
For one site's two thermal jumps, diagonalize the joint density, with eigenvalues \(p_i\). For each unordered pair \(i,j\) the two transition weights have symmetric part
\[
 a_{ij}=\frac{\gamma}{2}(|\langle i|\sigma_-|j\rangle|^2+
                                  |\langle i|\sigma_+|j\rangle|^2)
\]
and antisymmetric part of modulus at most \(|b|a_{ij}\). With \(x=|p_i-p_j|/(p_i+p_j)\), the pair contribution to \(\Tr(\dot\rho\log\rho)\) is at most \(2a_{ij}(p_i+p_j)(-x+|b|)\operatorname{artanh}x\). The excess above half the symmetric contribution is nonpositive for \(x\ge2|b|\). For \(x<2|b|\le1/2\), use \(\operatorname{artanh}x\le4x/3\) and \(x(|b|-x/2)\le b^2/2\). Summing over unordered pairs and using \(\sum_{j\ne i}a_{ij}\le\gamma/2\) bounds the excess above half the cold production by \((2/3)\gamma b^2\) per site. The Hamiltonian has zero entropy derivative, and added \(Z\) dephasing cannot increase \(D_V\).

At \(b=0,\alpha=1/2\), the generator on that site is \((\gamma/4)(\ad_X+\ad_Y-2\id)\). Its contribution to \(D'_V\) is \(-(\gamma/4)\sum_{P=X,Y}D(\rho\Vert P_i\rho P_i)\). The commuting pinches \(E_P=(\id+\ad_{P_i})/2\) satisfy \(E_XE_Y=\Pi_i\), tracial replacement on \(i\). The relative-entropy identity across a conditional expectation and data processing give
\[
 D(\rho\Vert\Pi_i\rho)
 =D(\rho\Vert E_X\rho)+D(E_X\rho\Vert E_XE_Y\rho)
 \le \tfrac12\sum_{P=X,Y}D(\rho\Vert P_i\rho P_i).
\]
The last step uses convexity in the second argument. The left side is \(\log 2-H(i\mid V\setminus i,E)\). Strong subadditivity and the conditional entropy chain rule bound its sum over \(i\) below by \(D_V\). Consequently
\[
 D'_V\le -\gamma D_V/4+(2/3)\gamma |V|b^2,\qquad
 D_V(t)\le e^{-\gamma t/4}D_V(0)+(8/3)|V|b^2(1-e^{-\gamma t/4}).
\]
The proof for singular inputs follows by regularization on the support of \(\rho_E\) and continuity. In an isolated bath-start region \(D_V(0)\le(8/3)|V|b^2\). A marginal with target overlap \(1/2+\delta_0\) has entropy deficit at least \(2\delta_0^2\) by applying its one-spin test and Pinsker. Data processing gives the area lower bound in Proposition~\ref{prop:resource}.

Here is the locality step for the time bound, including independence from the transverse damping. For a norm-one local observable \(O_A\), in backward time let \(f_X\) be the supremum of the norm of \(K_X(O)\) over local maps \(K_X\) on a footprint \(X\) with norm at most one and \(K_X(I)=0\), allowing spectator factors. In a product formula for the true simultaneous adjoint, a product of onsite unital contractions cannot increase \(f_X\): the inside factors are absorbed in \(K_X\) and the outside factors contract after commuting past it. During Hamiltonian evolution, terms disjoint from \(X\) form a contraction in the variation-of-constants equation, and the others contribute at most \(2\|H_Y(t)\| f_Y\) for \(Y\cap X\ne\varnothing\). The initial bound is \({\bf1}_{X\cap A\ne\varnothing}\). Iteration, or its ordered integrals in the limit of alternation, gives
\[
 f_X(t)\le \sum_{j\ge \ceil{\operatorname{dist}(X,A)/R}}
            \frac{(2k_R Jt)^j}{j!}
 \le \exp\!\big(2\mathrm e\,k_R Jt-\operatorname{dist}(X,A)/R\big).
\]
An additive fixed change of the lower path length has no effect on the following bounds. The row sum uses \eqref{eq:incidence}. This is the finite-range Liouvillian locality estimate with on-site factors removed from the propagation velocity \cite[compare Theorems 1--2]{BarthelKliesch}. When comparing the site test with a ball-restricted evolution, keep all its on-site noise and drop the cross-boundary Hamiltonian terms. Duhamel and the estimate give error at most a constant times \(Jt\) times the ball size times \(\exp(C_R Jt-\operatorname{rad}/R)\). A radius \(C_{R,\delta_0}(1+Jt)\) suffices for accuracy \(\delta_0/2\). Choose the constant large enough to dominate the polynomial factor. The truncated one-site experiment still starts from its independent bath product. Its entropy budget and area \(O_{R,\delta_0}((1+Jt)^2)\) imply \(b^2(1+Jt)^2\ge c_{R,\delta_0}>0\). This proves the claimed time lower bound as \(b\to0\). It does not replace the distributed-write proof, which permits global decoding and arbitrarily large encodings.

\section{A coherent interface for a single unknown qubit}
\label{app:interface}

Theorem~\ref{thm:ft} needs initialized classical inputs and terminal decoded bits. A separate interface turns the same construction into a writable physical quantum memory on a stricter sufficient constant. This distinguishes the hard regime from a device that prepares a hard classical output but cannot accept or return a protected quantum state.

\begin{proposition}[A physical input and a physical return]\label{prop:bare}
Fix a constant \(0<\delta\le1/10\). There is an effective \(c_\delta>0\) such that \(0<b\le b_0\) and \((1+\alpha)r\le c_\delta b\) allow the following operation on the same hardware. A specified bare input site holds an unknown qubit jointly with an inaccessible reference. All other sites start in the bath product. Predetermined bounded local controls encode, execute \(M\) protected identity periods, and return the qubit to a known physical site with half-diamond error at most \(\delta\). For fixed code constants \(A_{\rm w},A_{\rm t}>1\), one may take \(\ell=O(\log\log(2+M/\delta))\) levels, occupied sites \(O_\delta((1+\alpha)b^{-2}\log(2/b)A_{\rm w}^{\ell})\), write and read time \(O_\delta(A_{\rm t}^{\ell}/((1+\alpha)\gamma))\) each, and hold time \(O_\delta(M A_{\rm t}^{\ell}/((1+\alpha)\gamma))\). The lifespan is selected when sizing the device. At fixed bath parameters a bare physical entry or exit retains a fixed bottom-level error allowance.
\end{proposition}

\subsection{The deterministic code facts}

Use the CSS code and local working periods of Aharonov and Ben-Or \cite[Theorem 4, Sections 4.4--4.10 and 7.2--7.5, and Theorem 13]{AB}. Let its length be \(m\), correction capacity \(d\) and geometric spread \(l\), with threshold count \(s_*=1+\lfloor d/l\rfloor\) as in the chosen geometric implementation. Write \(V_0=I\), \(V_{j+1}=V_j^{\otimes m}V_1\) for its concatenated isometries. A recursively sparse output support at level \(j+1\) has sparse intersections in all but at most \(d\) of the \(m\) child blocks. A deviation from an encoded state is equality on the complement of such a support in every block, jointly with the reference.

The two deterministic assertions in the proof of their Lemma 8 are used. Under a sparse physical path, a level-\(j\) working period forwards a prior \(j,d\)-deviation to a \(j,d\)-deviation of the ideal encoded result. It also maps \emph{arbitrary} input blocks to a \(j,d\)-deviation of some encoded joint state. The second assertion uses their Definition 15, which requires that ideal correction project arbitrary inputs into the code. These assertions hold jointly with the inert reference: one may include it as additional, mathematically encoded isolated blocks, assigning perfect idle and no noise to those blocks. The support-tracking proof of Lemma 8 assigns deviations to locations and bad child supports. No faulty location touches a reference block. In the second assertion applying an ideal projection to arbitrary active inputs preserves the reference system and still places the output on the active code space. The inductive sparsity argument then gives the deviation with all reference sites in its unaffected marginal. Any physical nuisance registers at a faulty location are part of the shared environment of Section 2.10 of \cite{AB}. They remain distinct from the inert reference. These arguments use no measurement or hardware for the mathematical reference blocks.

For the interface use a coherent encoder and decoder rather than the external classical routines of \cite{AB}. For a CSS description \(C_2\subset C_1\subset\mathbb F_2^m\) with \(\dim(C_1/C_2)=1\), choose \(u_1\in C_1\setminus C_2\) and a basis of \(C_2\). Extend these vectors to a basis of \(\mathbb F_2^m\). Put Hadamards on the blank input coordinates indexed by the \(C_2\) basis, then execute the invertible binary basis change by CNOT and SWAP. This is a fixed Clifford \(U_{\rm CSS}\) taking input \(a\), with the required blanks, to \(|C_2|^{-1/2}\sum_{c\in C_2}|au_1+c\rangle\). It defines the coherent isometry also for superpositions. List every required blank as a RESTART.

The fixed recovery \(D_1\) applies \(U_{\rm CSS}^{\dagger}\), then uses a coherent control on the syndrome bits to remove the logical Pauli. The syndrome is the computational label of the originally blank inputs after the inverse Clifford. For all correctable Paulis of a given syndrome the logical Pauli agrees up to phase, by the code error-correction conditions \cite{KnillLaflamme}. Use a fixed extension on invalid syndromes. This is implemented by finite reversible equality tests, controlled single-qubit Paulis, blank preparation and retiring the work and syndrome wires. For a state that agrees with an ideal encoded state on the complement of at most \(d\) positions jointly with the reference, the same recovery works. Indeed purify both states and use purification equivalence on the omitted sites and purifier \cite{Uhlmann}. The isometry relating the purifications acts on these sites and the purifier alone. Expand it in the error basis on those sites. Coherent correction of each supported error gives the same logical state and reference, with its own syndrome and purifier action. Thus the actual corrected joint logical marginal is the ideal one. The argument extends to separate correctable supports in multiple blocks by a tensor error basis, even if their errors are correlated.

Inductively \(D_j=D_1\circ D_{j-1}^{\otimes m}\) exactly decodes a \(j,d\)-deviation. Good child marginals are recovered jointly with their reference. Trace-preserving decoding of the at most \(d\) remaining children cannot affect that joint marginal. The outer \(D_1\) then corrects their errors. For initialized circuits measured in the computational basis, one can instead use the recursive classical output of \cite[Lemma 9]{AB}. The joint law of the output bit string is determined by the unaffected decoded marginals on each sparse set, including correlations. This gives the terminal procedure used in Theorem~\ref{thm:ft}.

\subsection{Compose the interface, protection and recovery}

The write ascends in temporally disjoint stages of depths \(j=0,\ldots,\ell-1\), implementing the fixed encoder at level \(j\) before regrouping its \(m\) encoded children as one level-\(j+1\) block. Fresh virtual blanks come from counted preparation rectangles using the same RESTARTs. The live input is never restarted. The first bare period starts at time zero, so a physical unprotected waiting time for the initial factory is part of this period's charged guard. At every stage require all its maximal rectangles good. The first assertion of Lemma 8 gives the \(j,d\)-deviation on the joint child output before regrouping, hence the \((j+1),d\)-deviation after regrouping. The protected hold uses \(M\) good level-\(\ell\) working periods for the identity.

For descent from level \(j+1\) a good path can have up to \(d\) completely invalid level-\(j\) children. First perform a level-\(j\) error-corrected identity working period on each child. By the second assertion of Lemma 8 these outputs are \(j,d\)-deviated from some joint encoded state. For the originally valid children, apply its first assertion with the other children and nuisance outputs treated as environment. After conceptual decoding their joint marginal with the reference is therefore the correct outer-code marginal. The resulting joint state across the virtual children is an ordinary \(d\)-deviation from the outer code. The level-\(j\) simulation of the fixed recovery \(D_1\) is now applied to valid encoded input blocks with their deviations, and corrects just those outer errors. Its single output is \(j,d\)-deviated from the intended qubit. Continue to the scheduled bare output site. This preliminary correction on every child is essential for using a noisy lower-level simulation on all the inputs of \(D_1\).

For geometry reserve each block's child intervals consecutively on the virtual line, with a fixed additional number for workspace in the one-step stencil. The surviving port always lies in the first child interval. Ascent and descent take place within these reserved intervals without translating a whole encoded block across the array. The cleanup of a child uses only its own interval. Ordinary swaps and all idles count in the geometric working periods. The bottom implementation is the strip construction of Section~\ref{sec:computation}, using a common clock for all allocated sites from the outset. Previously unused data slots enter through RESTART at their designated representatives. Wash failures are assigned to their true contacts across the different stages. Thus \eqref{eq:inclusive} still holds for all bottom locations, including bare and encoded waits.

The signed indicator argument giving \eqref{eq:threshold} multiplies the inclusive strengths \(\eta_{j_a}\) for any set of disjoint maximal rectangles of depths \(j_a\), by descending to their disjoint leaves. If \(V_0'\) bounds the number of maximal rectangles used in both interfaces at each lower depth, then a final inclusion--exclusion bounds the bad sum in diamond norm by
\[
 \exp\!\left(V_0'\sum_{j<\ell}\eta_j+C_0 M\eta_\ell\right)-1
\]
with fixed \(V_0',C_0\). Choose \(p,e,v\) small so that the first term inside the exponential is at most \(\delta/8\), using the geometric decrease of \(\eta_j\), and then choose \(\ell\) to make the second at most \(\delta/8\). The two-sided wash and guard arguments continue to work with those constants, and require a smaller ratio bound \(c_\delta\) from \eqref{eq:choose-hard}. Every expanded good path gives the exact identity channel on the returned port and reference. Normalization bounds the scalar error by the bad sum, as in the terminal readout proof. The strict margin pays finite control precision. The width and time estimates follow from the fixed multiplication of stencil dimensions at each level and the strip costs \eqref{eq:running}. This proves Proposition~\ref{prop:bare}.

\section{Shared-path sampling and the finite correlation certificate}
\label{app:finite}

\subsection{An exact joint law for the checkerboard class}

Consider the class with no Hamiltonian terms changing any \(Z_j\), \(j\in L\), and at most one site in \(A\) in each term. A diagonal term involving only \(L\) is allowed. For inputs diagonal on \(L\), the state remains block diagonal on these spins. In each block \(z_L\) their bath generator produces the classical flips \(z_j\mapsto-z_j\) at rate \(\gamma(1-bz_j)/2\). These rates are independent of all quantum states and the other labels. Given the resulting paths, each conditional Hamiltonian on \(A\) is a sum of separate one-site controls. The diagonal-only energy on \(L\) drops out. An elementary forward equation, obtained by evolving under the on-site Lindblad generator between successive flips and summing the classical arrivals and exits, is precisely the diagonal block equation of \eqref{eq:model}. For a product initial state, the conditional quantum states therefore factorize across \(A\) for every path of \(L\). The full measured joint law is obtained by drawing one common path for every \(j\in L\), advancing every target conditional on those paths, and using its final one-qubit POVM. Use the final drawn labels for the other POVMs. This is the stochastic Liouville representation \cite{Kubo} for this exact invariant class.

Equivalently, use independent rate-\(\gamma\) clocks on \(L\) that redraw the current label from stationary mean \(b\). Their hidden paths are sampled in software only. For a time longer than \(W=\log(4n/\epsilon)/\min(\gamma,\Gamma_2)\), go directly to the last \(W\) time units. Draw \(L\)'s independent relaxed marginals there. The full conditional quantum state is a product at that cut given the entire earlier paths. Along a fixed later path, the difference of two local Bloch vectors satisfies a homogeneous rotation plus diagonal damping, hence its Euclidean norm contracts at rate at least \(\min(\gamma,\Gamma_2)\). Replacing the conditional product input by any fixed product at the cut costs at most \(n e^{-\min(\gamma,\Gamma_2)W}\) in TV. Coupling with the same future paths and telescoping on \(A\) prove this even after the earlier paths are integrated out. Clipping the Poisson count, dyadic times and fixed-size rational-panel propagation give polynomial bit operations on the retained time in the general class at fixed rates, using the estimates below for the finite case. There is no factor from the complete binary horizon.

\subsection{Calculating and sampling the correlation}

For fixed neighbour labels the \(X,Y,Z\) vector of a target with conditional Hamiltonian \(hX+\Delta Z\) has the augmented generator
\[
 \begin{pmatrix}
 -\Gamma_2&-2\Delta&0&0\\
 2\Delta&-\Gamma_2&-2h&0\\
 0&2h&-\gamma&\gamma b\\
 0&0&0&0
 \end{pmatrix},\qquad
 \Delta=\varsigma g(z_E+z_W-z_N-z_S).
\]
Changing the sign of \(\Delta\) negates the first output and preserves the other two for the same bath initial vector. The four longitudinal paths are independent at a fixed interior target. Interchanging the axes shows that each one-site transverse marginal is fair. This also works with the balanced pair of neighbours used at the boundary.

For the mean of \(X_aD_a\) propagate a 64-entry vector of unnormalized \((x,y,z,\operatorname{trace})\) for the 16 possible neighbour labels. Within each label use the displayed matrix and include exact gains and losses for the four two-state thermal chains. This linear generator \(G\) has column-sum norm at most \(11.125\) at the specified parameters. Start each block at \(p_z(0,0,b,1)\) with the known stationary product probability \(p_z\). The linear functional \(\sum_z x_z(z_E+z_W-z_N-z_S)/4\) gives the correlation. Exact rational multiplication through Taylor order 140 gives an absolute remainder at most
\[
 \frac{(1+b)(11.125)^{141}}{141!\,(1-11.125/142)}<2.18\,10^{-96}.
\]
Insertion of the independent assignment channel multiplies the answer by \((1-2/128)^2\). For the positive sign the resulting mean is \(0.01907628235904\) to the shown decimal precision. The negative sign gives its negative. Sixteen stars with centers separated by four sites have disjoint path variables and independent assigned observations. For \(K\) images the one-sided error of choosing the sign of their mean is at most \(\exp(-16K|\mu|^2/2)\) for assigned mean of magnitude \(|\mu|\), by Hoeffding for observations in \([-1,1]\). This gives the sufficient count reported in Section~\ref{sec:examples}.

A full-record implementation uses independent capped Poisson counts for the \(L\) spins, the same dyadic event times wherever a longitudinal spin occurs, and exact dyadic draws for the labels. The cap is 14, count thresholds have 92 fractional bits, and event-time grid size is \(2^{-30}\). Moving each event earlier by at most one grid point changes its incident Hamiltonian terms by at most \(8g\) integrated over that time shift. The expected sum and Duhamel bound the TV cost by \(8g |L|\gamma T\,2^{-30}\) at \(T=1\). Events in the same grid bin can preserve their order within each site's list, or be populated by independent labels in that order. The Poisson tail per spin is bounded by \((1/4)^{15}/(15!(1-(1/4)/16))\). A degree-60 alternating series for \(e^{-1/4}\) and 92-bit rational threshold rounding together cost at most \((2\cdot14+1)2^{-92}+10^{-70}\) per spin.

Each interval between the retained events uses a dyadic sum of substeps. At each of the five detunings and every possible rounded binary substep size, precompute the exact rational Taylor expression through order 119 for the augmented \(4\times4\) matrix exponential, then floor its entries to 92 fractional bits. The Taylor error is bounded in maximum row-sum norm by \(e^{11}11^{120}/120!<2^{-92}\). The exact affine propagation contracts Euclidean differences on the Bloch components, while the trace component stays one. As long as the accumulated Bloch error is at most one, the rounded multiplier and state floor cost at most \(25\cdot 2^{-92}\) per substep: with vector Bloch norm at most two, its augmented \(1\)-norm is at most \(1+2\sqrt3\), and entry and state errors give the preceding bound by the triangle inequality. There are at most \(31(1+4\cdot14)\) substeps per target, so the hypothesized error bound remains valid. The final Bernoulli and assignment draws use exact dyadic thresholds, clipped to a valid interval. The sum of all timing, count and substep errors gives TV below \(2.39\,10^{-7}\) for a whole image. The small vector check of the mean and the full-record timing are separate calculations.

One can also obtain a signal inside the conservative common low-polarization regime without this particular numerical operating point. In \eqref{eq:checker} take \(h=g=1\), \(\gamma,\Gamma_2\le1\), \(0<b\le1/2\) and \(T=1/64\). Divide the Bloch components by \(b\) and augment by one. The initial vector is \((0,0,1,1)\), sent by the generator to \((0,-2,0,0)\). The second ordered term for \(x/b\) is \(4\int_0^T v\Delta(v)\,\dd v\). Its signed mean after multiplication by \(D_a(T)\) is \(4(1-b^2)\int_0^T v e^{-\gamma(T-v)}\,\dd v\) because the \(L\) paths are independent stationary two-state chains. The absolute higher-order remainder is at most \(2\cdot 11^2e^{11T}T^3/6\). Taking the difference gives a signed correlation of at least \(0.72b T^2\) prior to assignment. A growing number of disjoint stars permits a fixed-confidence sign decision using \(O(b^{-2})\) star shots at these fixed \(T\) and control scales. For each fixed \(\alpha\) this includes \(b\) in \eqref{eq:hot} at small enough \(r>0\). The sufficient bias may be extremely small.

\subsection{Forgetting under the checkerboard controls}

For a longitudinal site \(j\), the off-diagonal \(01\) state block \(X\) on the other sites and reference has generator \(-i(H_0X-XH_1)-\Gamma_2X\) plus the bath on the other sites, with \(H_0,H_1\) the two diagonal Hamiltonian blocks. The two different unitary multipliers preserve trace norm and the bath is contractive, so the block's trace norm decreases by a factor at most \(\exp(-\Gamma_2t)\). A positive trace-one joint state has off-diagonal block trace norm at most \(1/2\), from positive block factorization and Cauchy--Schwarz. Dephasing this label commutes with the evolution. Dephasing every longitudinal site by telescoping therefore costs at most \(\tfrac12|L|e^{-\Gamma_2t}\) in half trace norm, uniformly including a reference.

On the remaining diagonal blocks draw all longitudinal redraw clocks independently of the initial state. For \(0\le u'\le t\), except with probability at most \(|L|e^{-\gamma u'}\) all have redrawn by \(u'\). The labels at that time then have their independent stationary law and are independent of the original reference. On the future interval, compare conditional evolution on each quantum site to the same one restarted at \(I/2\) at \(u'\). This is permitted even for arbitrary correlated input across the quantum sites. Indeed the local homogeneous Bloch operator has norm at most \(e^{-\min(\gamma,\Gamma_2)(t-u')}\). In the joint Pauli expansion of a tested site and its extended reference the three nonidentity reference coefficients have norm at most one, so its half-diamond distance to replacement by its tracial-input output is at most \(\tfrac32 e^{-\min(\gamma,\Gamma_2)(t-u')}\). Tensor telescoping over those sites and integration over the shared future paths give an input-independent comparison output tensored with the original reference. The clock success/failure event is input independent and the failure branch costs at most its probability. The total channel bound is
\[
 \tfrac12 |L|e^{-\Gamma_2 t}
 + |L|e^{-\gamma u'}
 + \tfrac32 |A|e^{-\min(\gamma,\Gamma_2)(t-u')}.
\]
For \(|L|=|A|=128\), \(\gamma t=48\), \(u'=t/3\) and \(\Gamma_2/\gamma=1/2\), it equals \(64e^{-24}+320e^{-16}<3.61\,10^{-5}\). This gives the stated error and Bell overlap after arbitrary decoding, independent of whether the earlier writing controls satisfied the checkerboard condition. The common continuation itself must satisfy it.

\end{document}